\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=15.6cm,textheight=22.6cm,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,tikz}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={The second and third moduli in convex polynomial approximation},pdfauthor={Mingchang Liu}}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\dist}{dist}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\begin{document}
\title[Convex approximation on convex bodies]{The second and third moduli in convex polynomial approximation}
\author{Mingchang Liu}
\date{}
\begin{abstract}
On every convex body of diameter $D$ in $\mathbb R^d$, a continuous
convex function $f$ admits a polynomial of degree at most $n$ with
uniform error at most $C_d\omega_2(f,D/n)$. Its Hessian form is a
sum of polynomial squares on the whole space. A possibly different
polynomial of degree at most $n$ with this certificate gives $L^p$
error at most $C_d\min\{p,\log(en)\}\omega_{2,p}(f,D/n)$
simultaneously for $1\le p\le\infty$. In dimensions $d\ge2$, a
uniform-norm estimate with the third modulus requires degree at least
of order $n^{3/2}$, even for convexity on the body alone. Degree
$O_{d,\varepsilon}(n^{3/2+\varepsilon})$ suffices with the same
certificate for every $\varepsilon>0$.
\end{abstract}
\maketitle

\section{Introduction}

How accurately can a convex function be approximated by convex
polynomials if its values are known only on a convex body? On an
interval, the second and third ordinary moduli of smoothness both
give Jackson estimates at degree $n$ for $n\ge2$, with convexity
required on the interval. See Shvedov \cite{Shv1} for the second modulus
and Hu,
Leviatan and Yu \cite{HLY} and Kopotun \cite{Kop} for the third.
See also \cite[Tables 3 and 3a]{survey}. In several variables Shvedov
\cite[Theorem~1]{Shvedov} obtained a first-modulus estimate. Konovalov, Kopotun
and Maiorov \cite[p.~957]{KKM} asked whether the second or third
modulus could take its place, and whether analogous estimates hold
in integral norms. We show that in the uniform norm the two questions
have different answers already in the plane.

A convex body is a compact convex set with nonempty interior.
Let $K\subset\R^d$ be such a body, put $D=\operatorname{diam}K$ and
write $\Pi_n$ for the real polynomials of total degree at most $n$.
We write $\|\cdot\|_K$ for the uniform norm and $\|\cdot\|_p$ for
the $L^p(K)$ norm.
For $r=2,3$ put
\[
 \Delta_h^r f(x)=\sum_{j=0}^r(-1)^{r-j}\binom rj f(x+jh),\qquad
 \omega_{r,p}(f,t;K)=\sup_{|h|\le t}
 \|\Delta_h^r f\|_{L^p(K\cap(K-rh))}.
\]
We use Lebesgue measure and put $1/\infty=0$. We write
$\omega_r=\omega_{r,\infty}$ for the uniform modulus. For continuous
data one may include all boundary chords in this supremum, since
contracting any chord toward an interior point approximates it by
interior chords with no increase of step. Convexity of $K$ makes
the whole segment admissible. We often translate
the second difference to its midpoint. For matrices, $\preceq$ denotes
the positive semidefinite order. A polynomial $P$ is \emph{SOS-convex}
if for finitely many real polynomials $q_j$ one has the identity
\begin{equation}\label{eq:sos}
 v^\top D^2P(x)v=\sum_j q_j(x,v)^2\qquad (x,v\in\R^d).
\end{equation}
Each $q_j$ is linear in $v$, since neither highest-degree squares
nor constant squares can cancel. Thus \eqref{eq:sos} is the Hessian
factorization of Helton and Nie \cite{HN}. It implies convexity on
$\R^d$. The converse fails in general \cite[Theorem~5.1]{AP}.

\begin{theorem}\label{thm:main}
For every continuous convex $f$ on $K\subset\R^d$ as above and every
integer $n\ge1$ there is an SOS-convex $P\in\Pi_n$ with
\[
 \|f-P\|_K\le C_d\,\omega_2(f,D/n;K).
\]
\end{theorem}

The constant is independent of the shape of the body. For example,
if the Hessian of $f$ is bounded in operator norm by $M$ in the
interior, integration along chords gives error at most $C_dMD^2/n^2$.
Bondarenko, Prymak and Shevchuk \cite[Theorem~1.1]{BPS} proved the
second-modulus estimate on the Euclidean ball with an approximant
convex on all of space. An affine change gives the same conclusion
on ellipsoids. Theorem~\ref{thm:main} allows arbitrary boundary
geometry and gives the polynomial identity \eqref{eq:sos}.

Qualitative approximation with this identity already follows from
Shvedov \cite[Theorem~2]{Shvedov} and Curmei and Hall
\cite[Corollary~3.8(i) in the preprint]{CH}. First approximate $f$
by a globally convex polynomial. On a cube containing $K$, rescaled
to $[-1,1]^d$, approximate that polynomial in coefficient $\ell^1$ norm
by SOS-convex polynomials. Coefficient convergence implies uniform
convergence there. In one variable one can apply the two-variable
result to a polynomial independent of the second coordinate and then
restrict to an axis. Theorem~\ref{thm:main} controls the error at
each prescribed degree.

\begin{theorem}\label{thm:integral}
For every continuous convex $f$ on $K$ and integer $n\ge1$, there is
one SOS-convex $P\in\Pi_n$ such that simultaneously for $1\le p\le\infty$,
\[
 \|f-P\|_{L^p(K)}
 \le C_d\min\{p,\log(en)\}\,\omega_{2,p}(f,D/n;K).
\]
\end{theorem}

For each fixed finite $p$ this gives a Jackson estimate with constant
independent of $n$ and $K$. The polynomial in Theorem~\ref{thm:main}
may be different. For the third modulus even the degree must change.

\begin{theorem}\label{thm:power}
Let $d\ge2$. For every $\varepsilon>0$, every integer $n\ge1$ and
every continuous convex $f$ on $K$ there is an SOS-convex polynomial $P$
satisfying
\[
 \deg P\le C_{d,\varepsilon}n^{3/2+\varepsilon},
 \qquad
 \|f-P\|_K\le C_{d,\varepsilon}\,\omega_3(f,D/n;K).
\]
Conversely, fix such a body $K$, an exponent $1<p\le\infty$ and a
sequence of degrees $m(n)$. Suppose there is a constant $C$ such
that for every $n\ge1$ and every continuous
convex $f$ on $K$ there is a polynomial of degree at most $m(n)$,
convex on $K$, with $L^p$ error at most $C\,\omega_{3,p}(f,D/n;K)$.
Then
\[
 m(n)\ge c_{K,p,C}\,n^{3/(2+1/p)}
 \quad\text{for all sufficiently large }n .
\]
\end{theorem}

Thus the infimum of the admissible degree exponents in the uniform
norm is $3/2$. The upper bound follows from a stronger estimate.
At degree $O_{d,\sigma}(m^{1+\sigma})$ we can replace
$\omega_2(f,D/m;K)$ by its infimum after subtracting an arbitrary
quadratic, even though the remainder need not be convex
(Theorem~\ref{thm:relative}). Whether the exponent $3/2$ is attained
on every body remains undecided here. The lower bound is local. A thin strip inside
$K$ suffices, and only convexity in a single direction is tested.
A flat face yields a stronger lower bound at equal degree
(Proposition~\ref{prop:face}). In Appendix~\ref{sec:fixed} we construct one convex $C^2$ function on the cube
for which the degree-$n$ estimate fails along the same sequence of
degrees for every fixed $1<p\le\infty$ (Theorem~\ref{thm:fixed}).
Its Hessian can have modulus $O(h\log(e/h))$. The lower bound
does not settle the $L^1$ question.

\subsection*{How the proofs fit together}
Section~\ref{sec:strip} gives the counterexample first. The positive
results meet a different difficulty. A fixed average of nearby
translates preserves convexity, but near the boundary some translates
leave $K$. Extending the function by supporting planes controls its
values better than its slopes. In Section~\ref{sec:geometry} we make
the average narrower only in directions detected by nearby supporting
planes. In Section~\ref{sec:transfer} we convert the resulting Hessian
estimate into a sum of squares. The basic device is to estimate
polynomial coefficients in independent coordinates before identifying
the physical points that they represent.

For integral norms we can instead integrate the error along rays
on the regions where individual supporting planes are active
(Section~\ref{sec:integral}). For third differences we must also
allow an arbitrarily large quadratic part. Section~\ref{sec:relative}
varies the distribution of affine averages while keeping each
sampled map affine. This makes the estimates independent of the size
of the quadratic. We use $\lesssim$ for inequalities up to a constant
and $\asymp$ for the corresponding two-sided comparison. Unless
indicated otherwise, constants may depend on the dimension.

\section{Third differences and a moving strip}\label{sec:strip}

The third difference ignores any quadratic. This lets us add as much
curvature as we wish in the $x$ direction without changing the modulus.
We arrange for the missing curvature in the $y$ direction to lie in
a strip thinner than the resolution of a degree-$m$ polynomial. The
inclination of the strip is as important as its width.

\begin{lemma}\label{lem:bern}
Let $r>0$, $|u|\le r/2$, $m\ge1$ and $1\le p\le\infty$. If $\deg P\le m$
on $[-r,r]$, then for $j=0,1,2$,
\[
 |P^{(j)}(u)|\le C_r m^{j+1/p}\|P\|_{L^p[-r,r]} .
\]
\end{lemma}
\begin{proof}
The trigonometric polynomial $V(\theta)=\sin\theta\,P(r\cos\theta)$
has $L^p$ norm at most $C_r\|P\|_p$, by substitution. On an interval
of length $c/(m+1)$ about a maximum of $|V|$, its absolute value is
at least half the maximum by Bernstein's inequality. This proves
$\|V\|_\infty\lesssim m^{1/p}\|V\|_p$. Apply Bernstein's inequality
twice more and use $|\sin\theta|\ge\sqrt3/2$ in the range in question.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:power}]
After a translation and a change of scale we may assume that
$[-r,r]^d\subset K\subset[-1,1]^d$ for some $r>0$.
Write $x,y$ for the first two coordinates, $\nu=1/p$ (zero for
$p=\infty$), and choose
\[
 4\le m\le n^{3/(2+\nu)},\qquad t=m^{-1},\qquad
 c=(t^2 n^{-3})^{1/(4+\nu)}\le t,\qquad z=x-ty.
\]
Consider the quartic $B_0$ and its correction
\begin{equation}\label{eq:stripdata}
 \begin{aligned}
 B_0(x,y)&=\tfrac12 x^2y^2-\tfrac t3xy^3+\tfrac{t^2}{12}y^4
              -\tfrac{c^2}4y^2+50x^2/c^2,\\
 W(x,y)&=-\frac{(3c^2-z^2)_+^2}{12t^2},\qquad f=B_0+W .
 \end{aligned}
\end{equation}
Here $(B_0)_{yy}=z^2-c^2/2$. On $|z|<\sqrt3 c$ the correction
has $W_{yy}=c^2-z^2$ and restores the vertical curvature to $c^2/2$.
Off this strip $W=0$. Away from the joins,
\[
 f_{yy}\ge c^2/2,\qquad f_{xx}\ge100/c^2-2c^2/t^2,\qquad
 |f_{xy}|\le3+2c^2/t .
\]
The determinant is positive. The pieces join with matching first
derivatives, so restriction to lines proves joint convexity, including
on the joins by continuity. The nonquadratic terms in $B_0$ have
uniformly bounded third derivatives. Since $W$ is supported in a strip
of width $O(c)$, we have
\begin{equation}\label{eq:cost}
 \|W\|_p\lesssim_d c^{4+\nu}/t^2=n^{-3},\qquad
 \omega_{3,p}(f,D/n;K)\lesssim_d n^{-3}.
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,font=\small]
\definecolor{strip}{RGB}{19,99,105}
\begin{scope}
\fill[strip!16] (-1.01,-1.27)--(-.29,-1.27)--(1.01,1.27)--(.29,1.27)--cycle;
\draw[thin,gray](-2.10,-1.27) rectangle (2.10,1.27);
\draw[strip](-1.01,-1.27)--(.29,1.27) (-.29,-1.27)--(1.01,1.27);
\draw[thick,strip,densely dashed](-.65,-1.27)--(.65,1.27);
\draw[->](-1.80,-.88)--(-1.18,-.88) node[midway,below] {$x$};
\draw[->](-1.80,-.88)--(-1.80,-.15)node[above]{$y$};
\draw[<->](-.48284,-.24)--(.23716,-.24);
\node[anchor=west]at(.32,-.08){$2\sqrt 3 c$};
\node[anchor=east]at(.04,.93){$x=ty$};
\end{scope}
\begin{scope}[xshift=7.2cm,yshift=-.32cm]
\draw[->](-2,0)--(2.05,0)node[below]{$z$};
\draw[->](0,-.29)--(0,1.87);

\draw[strip,very thick,domain=-1.48:-1.225,samples=25]plot(\x,{\x*\x-.25});
\draw[strip,very thick,domain=1.225:1.48,samples=25]plot(\x,{\x*\x-.25});
\draw[black,densely dashed,domain=-1.225:1.225,samples=50]plot(\x,{\x*\x-.25});
\draw[strip,very thick](-1.225,.25)--(1.225,.25);
\foreach \x in {-1.225,1.225}{
 \draw[gray,dotted](\x,0)--(\x,1.25);
 \draw[strip,fill=white](\x,.25)circle(1.7pt) (\x,1.25)circle(1.7pt);}
\node[anchor=west,strip]at(.04,.49){$f_{yy}$};
\node[anchor=west,font=\scriptsize]at(1.27,.38){$c^2/2$};
\node[anchor=west,font=\scriptsize]at(1.27,1.10){$5c^2/2$};
\node[below]at(0,-.38){$(B_0)_{yy}$};
\node[below]at(-1.225,0){$-\sqrt3 c$};
\node[below]at(1.225,0){$\sqrt3 c$};
\end{scope}
\end{tikzpicture}
\caption{The correction in \eqref{eq:stripdata} acts in the strip
$|x-ty|<\sqrt3c$ (left, horizontal scale enlarged). On the right,
$f_{yy}$ follows the solid curve in $z=x-ty$. The dashed arc of
$(B_0)_{yy}$ is replaced by the constant $c^2/2$. At each join $f$
and $B_0$ agree to first order, but $f_{yy}$ jumps by $2c^2$.}
\label{fig:strip}
\end{figure}

Let $P$ be an admissible polynomial of degree at most $m$ and put
$R=P-B_0$. On the line $x=ty$, vertical convexity gives
$R_{yy}(ty,y)\ge c^2/2$. Hold the other variables fixed in $[-r,r]$.
The chain rule gives
\begin{equation}\label{eq:striptest}
 R_{yy}(ty,y)=\frac{d^2}{dy^2}R(ty,y)
           -2t\frac{d}{dy}R_x(ty,y)+t^2R_{xx}(ty,y).
\end{equation}
Test against $\chi\in C_c^2(-r,r)$ nonnegative of integral one.
Integration by parts replaces the first two terms by $\chi''R$ and
$2t\chi' R_x$ in the integral. By Lemma~\ref{lem:bern}, each
$x$ derivative costs a factor $m$, exactly canceled by $t$. Integrate
also in the remaining variables and apply H\"older's inequality to get
\[
 c^2\lesssim_{d,r}m^\nu\|R\|_p,\qquad
 \|P-f\|_p\ge c_{d,r}c^2t^\nu-C_d n^{-3}.
\]
The ratio of $c^2t^\nu$ to $n^{-3}$ is
$(n^3t^{2+\nu})^{(2+\nu)/(4+\nu)}$. This forces the asserted degree
bound, since degrees below four can be increased to four. In particular,
at $p=\infty$ and $m=n$ the ratio grows at least as $\sqrt n$.
\end{proof}

\subsection{Two obstructions at a flat face}
On the rectangle $K=[0,1]\times[-1,1]$, write $L_K(m,n)$ for the
supremum of the best uniform error at degree $m$ divided by
$\omega_3(f,D/n;K)$, over continuous convex $f$ with positive denominator.
Use a superscript $K$ or $\R^2$ to indicate where the approximating
polynomial must be convex.

\begin{proposition}\label{prop:face}
For $m,n\ge3$,
\[
 L_K^K(m,n)\gtrsim\max\{1,n^2/m^{4/3}\},\qquad
 L_K^{\R^2}(m,n)\gtrsim\max\{1,n^3/m^2\}.
\]
\end{proposition}
\begin{proof}
The constant follows even without convexity of the approximant. Indeed
the function $(1-16m^2x)_+$ has positive third modulus at most eight.
An error below $1/4$ would force a polynomial of norm at most $5/4$
to drop by $1/2$ in distance $1/(16m^2)$, contrary to Markov's
inequality on $[0,1]$.

For the first estimate assume $m\le n^{3/2}$. Put $s=m^{-2}$,
$c=(s^2 n^{-3})^{1/3}\le s$, $v=(s,1)$ and
\[
 B_1=xy^2/2-sy^3/3-cy^2/4+5(x-sy)^2/c,\qquad
 F=B_1+(c-x)_+^3/(6s^2).
\]
In the basis $e_x,v$, the Hessian of $B_1$ has entries $10/c,y,x-c/2$.
For $F$ the diagonal entries are at least $10/c,c/2$, respectively,
and the off-diagonal entry has absolute value at most $1+c/s\le2$.
Thus $F$ is convex. Its correction has height $n^{-3}/6$, so the third
modulus is $O(n^{-3})$. It is positive since $F=B_1$ for $x>c$
and its third difference there at a small vertical step $u$ is
$-2su^3$. For $R=P-B_1$ we have $D_v^2R(0,y)\ge c/2$
by continuity from the interior. Test as before at $x=0$ to obtain
\[
 c/2\le\int(\chi''R-2s\chi'R_x+s^2\chi R_{xx})(0,y)\,dy
 \lesssim \|R\|_K .
\]
This time each normal derivative costs $m^2$, canceled by $s$.
Subtracting the height of the correction proves the growing term
when it exceeds a fixed constant.

For global convexity consider instead the cubic
$F_A=Ax^2/2+(x+2/A)y^2$, with $A=4m^2$. Its Hessian determinant is
$2Ax+4-4y^2\ge0$ on $K$, and its third difference is $6h_xh_y^2$.
The polynomial $H(x)=P(x,1)+P(x,-1)-2P(x,0)$ must be nonnegative
on the entire real line. On $[0,1]$ it differs from $2(x+2/A)$ by
at most $4\|P-F_A\|_K$. At $x=-m^{-2}$ the latter affine function
equals $-m^{-2}$. By the Chebyshev extremal inequality,
\[
 m^{-2}\le4\|P-F_A\|_K T_m(1+2/m^2)\le4\|P-F_A\|_K\cosh 2 .
\]
The cubic itself is an admissible approximant on the rectangle.
\end{proof}

\section{Averages near the boundary}\label{sec:geometry}

Shvedov \cite[Lemmas~3 and 5]{Shvedov} used inner supporting planes
and polynomial kernels. Here we average an envelope of such planes over
ellipsoids whose axes vary with the point. This variation can introduce
negative curvature. We bound it by the Hessian of a function of bounded
height. In Section~\ref{sec:transfer} we make the
correction at the polynomial level. The distinction is important. A
small error in function values, even together with a small error in the
Hessian on $K$, would give no certificate on $\R^d$.

\subsection{Normalization}
Throughout the proof $B$ is the closed Euclidean unit ball. By the
ellipsoid theorem of F.~John \cite{FJohn} (see also Ball \cite{John})
we may take $B\subset K\subset dB$. Indeed, the map
$x\mapsto a+Sx$ back to the original body has $\|S\|\le D/2$, since the
image of $B$ lies in that body. We work with a large integer $m$, put
$t=1/m$ and normalize $\omega_2(f,t;K)=1$. We seek bounded uniform error
at degree $O_d(m)$. Constants in this proof depend only on $d$ and on
auxiliary functions fixed once for each $d$.

Here and below, subdivision of a chord into $k$ equal steps costs at
most $k^2$ in a second difference. Indeed,
$(T^k-I)^2=(I+T+\cdots+T^{k-1})^2(T-I)^2$ for the step translation $T$.
A zero second modulus implies affinity, first on small balls by midpoint
equality and then on $K$ by continuity. For bounded degrees, subtract
a supporting plane at zero. The residual at $x\in K$ is at most $d+1$
times the Jensen gap at zero on the chord from $-x/d$ to $x$. This
gap is at most twice the midpoint gap by concavity of the difference
between the chord and the function. Subdivision now suffices. For large
degrees, a bound $C_0m$ for the degree allows $m=\lfloor n/C_0\rfloor$,
since the pulled-back modulus is at most
$\lceil n/(2m)\rceil^2\omega_2(f,D/n;K_{\mathrm{orig}})$. The certificate
survives the affine substitution in position and the corresponding
linear substitution in direction.

\subsection{An envelope of inner tangents}
Put $L=\log(2m)$. Fix a smooth even probability density supported in
$B$, and write $\kappa_t$ for its dilation to radius $t$. Set
\[
 H(x)=\int f(x+u)\kappa_t(u)\,du,\quad
 x_a=(1-4t)a,\quad p_a=\nabla H(x_a),\quad
 \ell_a(y)=H(x_a)+p_a\cdot(y-x_a)
\]
for $x+tB\subset K$ and $a\in K$. Subtract $\ell_0$ from the data
and use the same notation for the new quantities. Let
$g_0=\max_{a\in K}\ell_a$ on $\R^d$.

\begin{lemma}\label{lem:envelope}
We have $\sup_a|p_a|\lesssim t^{-2}$ and
$\sup_{a\in K}|f(a)-\ell_a(a)|+\|f-g_0\|_K\lesssim1$.
For every $p\in\partial g_0(y)$ and $a\in K$,
\begin{equation}\label{eq:tangent}
 |p-p_a|\lesssim t^{-2}\bigl(|y-a|+L(t+\dist(y,K))\bigr).
\end{equation}
\end{lemma}
\begin{proof}
On the inner region with clearance at least $2t$,
$0\preceq D^2H\preceq M_0I$ with $M_0=C_dt^{-2}$. This follows by
pairing opposite translates against the second derivative of the
kernel, which has integral zero. Integration from zero gives the first
assertion. At $x=x_a$ the excess of $\ell_a(z)$ over $f(z)$ for $z\in K$
is at most
\[
 \int u\cdot\nabla f(x+u)\kappa_t(u)\,du
 =-\int f(x+u)\operatorname{div}(u\kappa_t(u))\,du .
\]
Indeed one can integrate the supporting inequalities at the interior
points of differentiability of $f$. Local Lipschitz continuity justifies
integration by parts. The last kernel is even, with zero mean and bounded
$L^1$ norm. This gives a constant bound. In the other direction use
$\ell_a(a)\ge 2H(x_a)-H((1-8t)a)$, the inequality $|H-f|\le1/2$
at these points and subdivision with step $4t|a|$.

For two anchors $x_a,x_b$, put
$G=H(x_b)-\ell_a(x_b)$ and $b_0=|p_b-p_a|$. A step from $x_b$ opposite
to $p_b-p_a$, of length $\min(t,b_0/M_0)$, stays in the inner region.
Apply Taylor's inequality to the nonnegative function $H-\ell_a$.
If $b_0\le M_0t$ this gives $b_0^2\le2M_0G$. Otherwise
$G\ge M_0t^2/2$ and $r=|x_b-x_a|>t$. Along the segment in direction $v$
of unit length, $|D^2H v|^2\le M_0D_v^2H$. Since
$G=\int_0^r(r-s)D_v^2H(x_a+sv)\,ds$, weighted Cauchy--Schwarz up to
$r-t$ gives
\[
 b_0\le\sqrt{M_0G\log(r/t)}+M_0t .
\]
Thus $b_0^2\lesssim M_0 L G$ in both cases. If $\ell_a$ is active
at $y$ and $b$ is nearest to $y$ in $K$, then
$G\le b_0|y-x_b|$. This gives \eqref{eq:tangent} first relative to $p_b$,
then relative to any anchor by the Hessian bound. The subdifferential is
the convex hull of the active slopes, as follows by taking directional
derivatives of the maximum.
\end{proof}

Smooth $g_0$ once more, at radius $m^{-8}$, with an even mollifier.
The resulting convex $g$ satisfies \eqref{eq:tangent} for $p=\nabla g(y)$
with a changed constant. Since $g_0(0)=0$, we have
\[
 |g(y)|\lesssim m^2(1+|y|),\qquad
 \|g-g_0\|_\infty\lesssim m^{-6},\qquad
 \|D^2g\|_\infty\lesssim m^{10}.
\]
For fixed $\beta>0$ put $e=t m^{-\beta}$. We shall use
\begin{equation}\label{eq:thin}
 |g(y)-\ell_a(y)|\lesssim (1+R)^2
 \quad\text{if}\quad
 |y-a|\lesssim t(1+R),\quad \dist(y,K)\lesssim e(1+R),\quad R\ge0 .
\end{equation}
In fact, for $b$ nearest to $y$ the inner Hessian bound gives
$|\ell_b(b)-\ell_a(b)|\lesssim t^{-2}(|b-a|^2+t|b-a|)$.
Use Lemma~\ref{lem:envelope} at $b$, then integrate
\eqref{eq:tangent} from $b$ to $y$. The additional factor $Lm^{-\beta}$
is bounded.

\subsection{Finding the directions in which to average}
For a unit vector $u$ let $s_u(x)=h_K(u)-u\cdot x$ be the slack of its
supporting inequality, with $h_K(u)=\max_{z\in K}u\cdot z$. Near a face
we want to shorten the average in its normal direction. Near an edge
we may have to shorten it in several directions. Choosing the individual
normals continuously would already be problematic for a polygon.
Instead we count independent normals at several scales and average
their orthogonal projections.

The scale $h$ determines which supports are near. The thresholds
$\eta_k$ distinguish $k$ independent normals, $\delta$ shortens the
average in their span, and the smaller radius $\rho$ keeps this span
under control within a coordinate chart. We choose
\begin{equation}\label{eq:scales}
\begin{gathered}
 \tau=1/100,\qquad \beta=\tau/(100\cdot 2^d),\qquad h=m^{-\tau},
 \qquad \delta=m^{-2\beta},\qquad \rho=m^{-1/8},\\
 \eta_1=1,\qquad \eta_{k+1}=\eta_k^2m^{-8\beta},\qquad
 h_k=C_*^{k-1}h\quad(1\le k\le d).
\end{gathered}
\end{equation}
Here $C_*$ is a large dimensional constant. In particular
$\eta_d^{-1}\le m^{0.04\tau}$, $\sqrt h/\eta_d\le m^{-10\beta}$
and $\rho=o(h)$. Call an error \emph{rapidly decreasing} if it is
$O_N(m^{-N})$ for every fixed $N$, uniformly over the data and body.

Let $D_k(x)$ be the minimum of $\sum_{j=1}^k s_{u_j}(x)$ over unit
vectors with $|u_1\wedge\cdots\wedge u_k|\ge\eta_k$. Each $D_k$ is
concave and $k$-Lipschitz. Convolve it with a smooth probability
density of radius $h/(100d)$ to get $\widetilde D_k$. The error is at
most $h/100$ and derivatives of order $r\ge1$ are $O_r(h^{1-r})$.
Let $V_k$ be a smooth cutoff of $\widetilde D_k/h_k$, equal to one up
to 2, zero from 3 onwards and strictly between elsewhere. Put
\[
 \alpha_0=\prod_{j=1}^d(1-V_j),\quad
 \alpha_k=V_k\prod_{j>k}(1-V_j)\ (k\ge1),\quad
 E_j=\exp(-\widetilde D_j/h_j),\quad E(v)=\sum_jD_v^2 E_j .
\]
The $\alpha_k$ sum to one. On $K+(h/10)B$,
\begin{equation}\label{eq:gates}
 E(v)\ge0,\qquad |D_v\alpha_k|\lesssim\sqrt{E(v)},\qquad
 |D_v^2\alpha_k|\lesssim E(v).
\end{equation}
Indeed on each transition $E_j\asymp1$ and $D_v^2E_j/E_j$ is the sum
of the squared first derivative and minus the second derivative of
$\widetilde D_j/h_j$. Both terms are nonnegative. Apply the product
rule. A vanishing $\alpha_k$ has all derivatives zero.

For fixed $k>0$, on the part of this neighborhood where $D_k\le4h_k$
use the local norm and its unit ball
\[
 \Lambda_x(v)=\sup_{|u|=1}\frac{|u\cdot v|}{s_u(x)+h},
 \qquad T_x=\{v:\Lambda_x(v)\le1\}.
\]
Thus $T_x$ consists of the displacements $v$ with $x\pm v\in K+hB$.
The sets $x+c T_x$ are the Macbeath regions of $K+hB$
\cite[Section~2]{AFM}. Choose a maximal disjoint family of open cells $x_i+c\,\mathrm{int}\,T_{x_i}$,
$c=1/(8\sqrt d)$. There are $O(h^{-d})$ cells since each contains
a ball of radius $c'h$. Intersecting cells have comparable corrected
slacks $s_u+h$, with ratio at most $(1+c)/(1-c)$. Hence their
$3c$-dilates about the chosen centers cover. For a John ellipsoid
$J_i\subset T_{x_i}\subset\sqrt d J_i$, take a nonnegative smooth bump equal to
one on $3c\sqrt d J_i$ and supported in $4c\sqrt d J_i$, translated to
$x_i$. On this support the corrected slacks lie between half and
$3/2$ of their values at $x_i$. Thus the disjoint small cells whose
bumps meet $x$ lie in a fixed dilate of $T_x$ about $x$, and each
occupies at least $(2c/3)^d|T_x|$. The overlap is bounded.
If $S$ is the sum of the bumps, multiply each by $\zeta(S)$ to
obtain weights $w_i$. Here $\zeta$ is smooth and nonnegative,
$s\zeta(s)\le1$ for $s\ge0$ and $s\zeta(s)=1$ for $s\ge1/2$.
On the covered set the weights sum to one locally. Differentiation in
ellipsoid coordinates gives
\[
 \sum_i|D_v w_i|\lesssim\Lambda_x(v),\qquad
 \sum_i|D_v^2w_i|\lesssim\Lambda_x(v)^2 .
\]
Ordinary derivatives of order $r$ cost $O_r(h^{-r})$.

Take a minimizing tuple at each $x_i$ and let $P_{ki}$ project
orthogonally onto the complement of its span. Write
\[
 W_0=I,\qquad W_k=\sum_i w_iP_{ki},\qquad
 A=\delta I+(1-\delta)\sum_{k=0}^d\alpha_k W_k .
\]
Then $\delta I\preceq A\preceq I$ and $\|D^rA\|\lesssim_r h^{-r}$.
We call a rank active if $\alpha_k>0$ and a cell participating if the
point lies in the closed support of its bump.

\begin{lemma}\label{lem:frame}
For $x\in K+(h/10)B$ and any rank active at $x$,
\[
 \|D_vW_k\|\lesssim m^{-8\beta}\Lambda_x(v),\qquad
 \|D_v^2W_k\|\lesssim m^{-8\beta}\Lambda_x(v)^2 .
\]
If $s_u(x)\le h$, then for any active $j,k$,
\begin{equation}\label{eq:short}
 |A(x)u|\lesssim\delta,\qquad |(W_k-W_j)u|\lesssim m^{-8\beta}.
\end{equation}
\end{lemma}
\begin{proof}
Each normal in a participating tuple has slack at most $C_1 h_k$,
$C_1=2(5+d/10)$, by corrected slack comparison. Choose
$C_2>C_1+4d+4$ and $C_*>10(d C_1+C_2+10d)$. If $0<k<d$ is active,
$D_k\le3.01h_k$ and $D_{k+1}\ge1.99h_{k+1}$. Adjoining a unit vector
of slack at most $C_2 h_k$ to a participating tuple would give too
small a sum for rank $k+1$. Its wedge must therefore be smaller than
$\eta_{k+1}$. Dividing by the old wedge gives
$|P_{ki}u|\le\eta_k m^{-8\beta}$. For $k=d$ this projection vanishes.
The least singular value of a tuple is $\gtrsim_d\eta_k$, by the
product formula for singular values. Applying the bound to each normal
of another participating tuple, in both directions, shows that the two
projections differ by $O(m^{-8\beta})$. Subtract one of them before
differentiating the partition of unity. This proves both derivative
estimates. If $s_u\le h$ then rank zero is inactive, and the same
projection bound proves \eqref{eq:short}.
\end{proof}

\subsection{The cost of moving the average}
Choose a real even Schwartz function $\psi$ with smooth compactly
supported Fourier transform and $\int\psi^2=1$. Set
\[
 Y=x+tA(x)z,\qquad F(x)=\int g(Y)\psi(z)^2\,dz .
\]
For $x\in K+4eB$ let $a$ be nearest to $x$ in $K$. If
$t(1+|z|)\le h/10$, a supporting inequality violated at $Y$ must have
slack at most $h$ at $x$. The same holds at $Y\pm tw$ for
$w=(W_k-W_j)b$, where $k,j$ are active and $|b|\le1$. By
\eqref{eq:short} all three points have distance at most $Ce(1+|z|)$
from $K$, since $\dist(y,K)=\sup_{|u|=1}(-s_u(y))_+$. Applying
\eqref{eq:thin} to the three points and using convexity at $Y$ gives
\begin{equation}\label{eq:direction}
 |(\nabla g(Y)-p_a)\cdot w|\lesssim t^{-1}(1+|z|)^2.
\end{equation}
For an arbitrary unit direction \eqref{eq:tangent} instead gives
$CLt^{-1}(1+|z|)$. The complementary tail is rapidly decreasing after
integration, by the global growth bounds. For $x\in K$, take $a=x$
in \eqref{eq:thin}. Evenness of $\psi^2$ cancels the linear part of
the tangent, so $\|F-f\|_K\lesssim1$.

Twice differentiating, we get
\begin{equation}\label{eq:split}
\begin{aligned}
 D_v^2F(x)&=U(x,v)+v^\top R(x)v,\\
 U(x,v)&=\int D^2g(Y)[v+t(D_vA)z,v+t(D_vA)z]\,\psi(z)^2\,dz,\\
 v^\top R(x)v&=t\int(\nabla g(Y)-p_a)\cdot(D_v^2A)z\,\psi(z)^2\,dz .
\end{aligned}
\end{equation}
The integral of the $p_a$ term is zero. In $D_v^2 A$, the terms
differentiating $W_k$ at least once have norm at most
$C m^{-8\beta}(\Lambda_x(v)^2+E(v))$ by \eqref{eq:gates} and
Lemma~\ref{lem:frame}. The other terms need more care. Fix an active
$j$. Since $\sum_kD_v^2\alpha_k=0$, we may replace $W_k$ in those terms
by $W_k-W_j$ and apply \eqref{eq:direction} with $b=z/|z|$. This is
where it matters that the estimate in these directions has no factor
$L$. We obtain
\begin{equation}\label{eq:Rbound}
 |v^\top R(x)v|\lesssim Lm^{-8\beta}\Lambda_x(v)^2+E(v)+|v|^2
 \qquad (x\in K+4eB).
\end{equation}

To control $\Lambda_x$ we use the universal barrier of Nesterov and
Nemirovskii \cite{NN}. We give the short moment argument for the bound
we need, cf.\ Lee and Yue \cite[Definition~3 and Lemma~1]{LY}.

\begin{lemma}\label{lem:polar}
For $0<h<1$ and $x\in K+(h/10)B$ put
$U_h(x)=\log\operatorname{vol}((K+hB-x)^\circ)$, where the polar of
$C$ is $\{y:y\cdot z\le1\text{ for all }z\in C\}$. Then
\[
 |U_h|\lesssim\log(2/h),\quad \|D^r U_h\|\lesssim_r h^{-r}\ (r\ge1),
 \qquad D_v^2 U_h\gtrsim\Lambda_x(v)^2.
\]
\end{lemma}
\begin{proof}
Polar coordinates give the volume as $d^{-1}\int (s_u+h)^{-d}\,du$
with surface measure on the sphere. Since $s_u+h\ge9h/10$,
differentiation gives the first two estimates. With expectation for
the probability measure proportional to the integrand and
$Z=u\cdot v/(s_u+h)$ we get
\[
 D_v^2U_h=d(d+1)\mathbb E Z^2-d^2(\mathbb E Z)^2\ge d\mathbb E Z^2 .
\]
The uniform second moment of the projection onto $v$ in the polar is
$d\mathbb E Z^2/(d+2)$. The maximum absolute projection is
$\Lambda_x(v)$. A homothety of ratio $1/4$ about an extremizer sends
the whole polar into the part where the absolute projection is at
least half this maximum.
\end{proof}

Consequently, writing
\[
 b(x)=|x|^2/2+U_h(x)/L+\sum_j E_j(x),\qquad G=D^2b,
\]
we have $\|b\|_K\lesssim1$ and
\begin{equation}\label{eq:barrier}
 G\succeq I,\qquad -CG\preceq R\preceq CG\qquad(x\in K+4eB)
\end{equation}
because $L^2m^{-8\beta}$ is bounded. The estimates on the larger
neighborhood $K+(h/10)B$ give
\begin{equation}\label{eq:smoothdata}
 \|D^r A^{-1}\|+\|D^r A\|+\|D^r b\|\lesssim_r m^{(r+1)/10},
 \qquad \|DG\|\lesssim m^{1/2}.
\end{equation}
Indeed, differentiating the inverse costs at most
$C_r\delta^{-(r+1)}h^{-r}$. All exponentials are bounded there by the
choice of $C_*$.

\subsection{Coordinates for the polynomial approximation}
In an ordinary coordinate box the kernel in $F$ could require degree
of order $m/\delta$. We place the short directions close to endpoints
of Chebyshev intervals. There an angular displacement of size $1/m$
produces a much smaller physical displacement.

Take a maximal $\rho$-separated set $\{a_i\}$ in $K$. Smooth bumps
equal to one on balls of radius $5\rho/2$ and zero outside radius
$3\rho$ have sum of squares at least one near $K+\rho B$. Multiply by
a smooth function of this sum equal to its inverse square root above
$1/2$ and zero near zero. This gives functions $p_i$, distinct from
the earlier slopes $p_a$, with $\sum_i p_i^2=1$ there and
$\|D^r p_i\|\lesssim_r\rho^{-r}$ by bounded overlap.

At $a_i$ take the largest $k$ with $D_k(a_i)\le4h_k$, or zero if
none. Take a minimizing tuple $u_1,\ldots,u_k$ with span $N_i$. Use
the coordinates $h+s_{u_j}$ on $[0,B_*]$, and orthonormal coordinates
on $N_i^\perp$ in $[-B_*,B_*]$, with $B_*>10d$ fixed. Normalize each
interval to $[-1,1]$. Denote the resulting affine map by $S_i$, its
inverse by $X_i$ and the point $X_i(\cos\theta)$ by $x_i(\theta)$,
with cosine taken componentwise. Then $S_i(K)\subset[-1,1]^d$,
$\|DS_i\|\lesssim1$ and $\|DX_i\|\lesssim m^{1/20}$, by the least
singular value bound. In the $30\rho$ ball about $a_i$ every coordinate
has distance at least $c_d h$ from both endpoints.

\begin{lemma}\label{lem:angular}
If $x$ and $x_i(\theta)$ both lie in this $30\rho$ ball, then
\[
 \|A(x)^{-1}D_\theta x_i(\theta)\|\lesssim1 .
\]
If also $s_u(x_i(\theta))\le10e$ for a unit $u$, then
$|u^\top D_\theta x_i(\theta)|\lesssim m^{-5\beta}$.
\end{lemma}
\begin{proof}
Since $\rho=o(h)$, every active rank $j$ in the ball satisfies $j\le k$.
Any participating normal has slack at most $C_2 h_k$ at $a_i$.
The adjoining argument of Lemma~\ref{lem:frame}, now using
$D_{k+1}(a_i)>4h_{k+1}$, places each such normal within
$\eta_k m^{-8\beta}$ of $N_i$. The assertion is automatic for $k=d$.
At $k=0$ only rank zero occurs and there is no support of slack $\le10e$.
Since $\eta_j\ge\eta_k$, each participating projector changes a vector
$w\in N_i^\perp$ by at most $Cm^{-8\beta}|w|$. Hence
$A^{-1}w=w+A^{-1}(I-A)w=O(|w|)$ throughout the ball.

The short coordinates lie at distance comparable to $h$ from their
near endpoints. Their inverse angular columns therefore have lengths
$O(\sqrt h/\eta_k)$, small even after multiplication by $\delta^{-1}$.
The other columns are bounded vectors in $N_i^\perp$. A normal in the
second assertion has slack at most $10e+30\rho$ at $a_i$, so the same
adjoining argument applies to it. This proves both estimates.
\end{proof}

\section{From angular approximation to polynomial squares}\label{sec:transfer}

We prove that, for a fixed sufficiently large $C_b$, the function
$F+C_b b$ differs on $K$ by a rapidly decreasing error from an
SOS-convex polynomial of degree $O_d(m)$. Two difficulties arise. A
partition of unity gives different polynomial expressions on overlapping
boxes. Also, an angular convolution uses points outside the body, where
\eqref{eq:barrier} may fail. In both cases we use an extra independent
variable and then impose an affine identity.

\subsection{Which errors can be corrected?}
Let $T_j$ denote the Chebyshev polynomial $T_j(\cos\theta)=\cos(j\theta)$.
We use sums or integrals of products
\[
 \prod_{\nu=1}^r T_{j_\nu}(\ell_\nu(x)),\qquad
 r\le C_d,\quad j_\nu\le C_dm,\quad |\ell_\nu|\le1\ \text{on }K,
\]
where the $\ell_\nu$ are affine. The \emph{mass} of a representation
is the sum or integral of the absolute coefficients. Call a polynomial
controlled if it has a representation of mass at most $m^{O(1)}$.
Write $P\equiv Q$ if $P-Q$ has a representation of rapidly decreasing
mass. For matrices apply this convention entry by entry. Multiplication
by controlled polynomials and any fixed number of differentiations
respect this relation. Indeed $|\nabla\ell_\nu|\le1$ by testing antipodes
of $B$, and $T_j'$ has Chebyshev coefficient sum at most $j^2$ by
the sine quotient formula. We use a bounded number of successive
products and at most polynomially many summands.

\begin{lemma}\label{lem:repair}
If $E$ is a symmetric polynomial matrix with $E\equiv0$, there is a
polynomial $V$ of degree $O_d(m)$ and rapidly decreasing norm on $K$
such that both $v^\top(D^2V\pm E)v$ are sums of squares. The same
conclusion holds with degree $O(N)$ throughout, for $N$ bounded by a
fixed power of $m$.
\end{lemma}
\begin{proof}
For a product $a$ as above, both signs of $a v_i v_j$ are dominated
in the sum-of-squares order by a sum of terms $r(\ell)^2|v|^2$, where
$r$ is a bounded power of a single $T_j$, or one. Indeed use
$2|a v_i v_j|\le a^2 v_i^2+v_j^2$, meaning the two completed squares.
Pad the factors of $a^2$ by ones to a power of two. Bisect the product
and apply $2AB\le A^2+B^2$ recursively to obtain the assertion.

For one such term write $u=\nabla\ell$, $w=u\cdot v$,
$D_r=2rr''-14(r')^2$. Then
\[
 D_v^2\bigl(|x|^2r(\ell)^2\bigr)-r(\ell)^2|v|^2
 =|r v+4r'w x|^2+D_r|x|^2 w^2
\]
with univariate factors evaluated at $\ell$. Add $q(\ell)+|x|^6$,
where $q''=D_r^2$ and $q(0)=q'(0)=0$. Completing the square costs
$(D_r^2+|x|^4)w^2/2$, covered by the added Hessian because $|u|\le1$
and $D_v^2|x|^6\ge6|x|^4|v|^2$ in the same order. The degree is at
most $\max(6,4\deg r-2)$ and the norm on $K$ is polynomially bounded
by Markov's inequality. Integrate these potentials against the absolute
coefficients. In fixed degree an integral of sums of squares with
integrable coefficients is a sum of squares by closedness. To see
closedness, integrate on a ball in the polynomial variables. The moment
matrix of the monomial basis is positive definite, so bounded integrals
bound the traces of the positive Gram matrices. Take a convergent
subsequence.
\end{proof}

We write $[w]$ for a polynomial of degree $O(m)$ approximating $w$
with rapidly decreasing error on a specified cube, whenever its existence
has been proved. A polynomial of degree $O(m)$ in a fixed number of
variables with rapidly decreasing norm on the \emph{whole cube} has
rapidly decreasing Chebyshev coefficient sum, by orthogonality and a
count of the coefficients. Thus any two brackets agree modulo $\equiv$
after substituting admissible affine coordinates. We can also multiply
brackets of polynomially bounded functions and integrate uniformly
bounded families of such approximations over a bounded parameter set.
Agreement only on the image of $K$ would not give this conclusion.

\subsection{Degree on one or two boxes}
Subscripts on brackets indicate the box coordinates $S_i$. A smooth
function with angular derivatives of order $r$ bounded by
$C_r m^{C+\gamma r}$ for a fixed $\gamma<1$, even in each angle, has
brackets in the cosines. Truncate the Fourier series at $m$ in each
coordinate. Integration by parts in a largest frequency gives rapidly
decreasing tails, also in every fixed algebraic derivative by
$\|T_j^{(k)}\|_{[-1,1]}\lesssim_k(1+j)^{2k}$.

For smooth physical cutoffs of bounded support with derivatives
$O_r(m^{C+r/3})$ we may take a single Cartesian bracket on a cube of
radius $C'm^{1/20}$ containing all the boxes $X_i([-1,1]^d)$.
The preceding argument applies after scaling. On each whole box this
polynomial agrees with the local bracket up to a rapidly decreasing
error. In particular the two are equivalent after substitution. The
same holds for derivatives and for constants plus such functions.

\begin{lemma}\label{lem:band}
Under a smooth cutoff supported in the $5\rho$ ball of a chart with
derivatives $O_r(\rho^{-r})$, the functions $F$, $\nabla F$, $D^2F$,
$U$ and $R$ have brackets in that chart. For $F$ and its derivatives
this also holds on two independent chart cubes at
$X=(1-\lambda)x_i+\lambda x_j$, $0\le\lambda\le1$, under the product
of the cutoffs, provided their centers are at most $6\rho$ apart.
The approximations hold with all fixed derivatives and are uniform
in $\lambda$.
\end{lemma}
\begin{proof}
First drop the $p_a$ term in \eqref{eq:split}, whose integral vanishes.
Thus no derivative of the nearest-point map is needed. Change the
integration variable to $y=X+tA(X)z$.
In particular $U(X,v)=\int D^2g(y)[T(X,y)v,T(X,y)v]\,dy$ with
\begin{equation}\label{eq:kernel}
 T(X,y)v=t^{-d/2}(\det A(X))^{-1/2}\psi(z)
 \bigl(v+(D_vA(X))A(X)^{-1}(y-X)\bigr),
 \quad z=mA(X)^{-1}(y-X).
\end{equation}
We show the same approximation for $T$ itself for bounded $y$. All
the other integrands are finite sums of the entries of $g,\nabla g,D^2g$
at $y$ times smooth factors, fixed powers of $z$, and $\psi^2$ or
its derivatives. Differentiation at fixed $y$ leaves this description
unchanged. We can truncate to a fixed $y$-ball containing the patches
with unit margin and insert a smooth cutoff to $|y-X|\le2m^{-2/3}$,
equal to one for $|y-X|\le m^{-2/3}$. The loss with any fixed number
of derivatives is rapidly decreasing, since $|z|\ge m|y-X|$ and the
other factors grow at most polynomially.

Include any fixed powers of $z$ in the Schwartz factor. Multiplication
by these powers differentiates its Fourier transform and preserves
compact support. By Fourier inversion it suffices to estimate terms
$a(\theta)\exp(im\varphi(\theta))$ with
$\varphi=\xi\cdot A(X)^{-1}(y-X)$ and $|\xi|\le C$.
Here $\theta$ comprises all the angles. For a pure derivative $\partial$
in any one of them,
\[
 |\partial^r a|\lesssim_r m^{C+4r/5},\qquad
 |\partial\varphi|\lesssim1,\qquad
 |\partial^j\varphi|\lesssim_j m^{4(j-1)/5}\quad(j\ge2).
\]
Indeed both endpoints and their segment are within $11\rho$ of
both centers. Apply Lemma~\ref{lem:angular} in the $30\rho$ ball
of the chart being differentiated, with $x=X$. This bounds
$A(X)^{-1}\partial X$ even when $X$ is not the endpoint.

For higher derivatives, let $\mathcal A$ denote $A$ or $A^{-1}$.
Each chain rule term in $\partial^j(\mathcal A\circ X)$ contains $D^k\mathcal A$
and $k$ derivatives of $X$ of positive orders summing to $j$.
Each of the latter is $O_j(m^{1/20})$, so \eqref{eq:smoothdata}
bounds the product by $C_jm^{(k+1)/10+k/20}\le C_jm^{0.1+0.15j}$.
In $\partial^j\varphi$ the term with all derivatives on the inverse
gains $m^{-2/3}$, and the other terms cost at most $C_jm^{0.15j}$.
These bounds give the asserted powers for $j\ge2$.

For the amplitude the distance cutoff costs $m^{2/3+1/20}$ per
derivative and the patch cutoffs cost $m^{1/8+1/20}$. Relative to
the determinant power itself, its derivatives of order $r$ are sums of
products of traces with factors $A^{-1}\partial^k(A\circ X)$,
where $k\ge1$ and the orders sum to $r$. Each factor costs at most
$C_km^{0.2+0.15k}\le C_km^{0.35k}$. The product rule therefore
leaves the stated allowance $m^{4r/5}$.

For a Fourier index $\nu$ with $N=|\nu|_\infty>C_1m$, choose the
largest coordinate and put $\Phi=m\varphi-\nu\cdot\theta$. For fixed
large $C_1$ we have $|\partial\Phi|\ge N/2$ on the support. Each term
after $r$ integrations by parts has the form, up to constants,
\[
 \frac{\partial^{j_0}a\,\prod_{i=1}^q\partial^{1+j_i}\Phi}
 {(\partial\Phi)^{r+q}},
 \qquad j_0+\cdots+j_q=r,\qquad j_i\ge1\ (i>0).
\]
It is bounded by $C_r m^C(m^{4/5}/N)^r$. Summing with any fixed power
of $N$ proves the assertion, including at the endpoints of the
algebraic intervals. All cutoff expressions extend by zero off the
patches and are even in each angle after Fourier inversion.
\end{proof}

\subsection{Matching the boxes}
For $W=F,b$ or one of their first derivatives, let $W_i$ be a
bracket in chart $i$ of $\chi_i W$, where $\chi_i$ is a smooth
nonnegative cutoff equal to one on the $4\rho$ ball and supported
in the $5\rho$ ball. If $p,q$ are smooth cutoffs in the respective
$3\rho$ balls, then
\begin{equation}\label{eq:overlap}
 [p][q](W_i-W_j)\equiv0 .
\end{equation}
Here and below the cutoff estimates also allow a fixed polynomial
factor for derivatives already taken. For disjoint supports use
Cartesian brackets of $pq=0$. Otherwise pass to the two independent
boxes. On their product the left side approximates
\[
 p(x_i)q(x_j)\int_0^1 DW((1-\lambda)x_i+\lambda x_j)
                         (x_i-x_j)\,d\lambda .
\]
By Lemma~\ref{lem:band} and the smooth estimates for $b$, this has
brackets in which the affine factors $x_i-x_j$ are left intact.
Subtract this polynomial, with the affine factors intact, from
the polynomial on the left of \eqref{eq:overlap} in the independent
variables. The difference is rapidly decreasing on the product cube,
so its coefficient mass is rapidly decreasing there. Now set the two
physical points equal. The affine factors vanish exactly.

We also need $\sum_i[p_i^2]\equiv1$. The smooth difference
$1-\sum_i p_i^2$ vanishes on $K+\rho B$. On a fixed cube containing
$K+2B$, split it by a smooth partition on balls of radius $\rho/10$.
For each nonzero piece $w$, projection onto the line from the nearest
point of $K$ to the center separates its support from $K$ by at least
$\rho/2$. In this projection take a smooth cutoff $\zeta$ equal to
one on the support and zero on $K$, with derivatives $O_r(\rho^{-r})$.
Approximate $\zeta$ on the projection of the whole cube. The polynomial
$[w](1-[\zeta])$ has rapidly decreasing mass by comparison on that cube.
The same univariate $[\zeta]$ restricted to the shorter projection of
$K$ has rapidly decreasing Chebyshev mass there, so $[w][\zeta]\equiv0$
as well. Sum over the polynomially many pieces. One may restrict
Cartesian brackets from a growing cube to this fixed cube before
comparing them.

Put $Q=\sum_i[p_i^2(F+C_b b)]_i$. On differentiating twice, every term
involving derivatives of $p_i^2$ cancels modulo $\equiv$. Indeed by
\eqref{eq:overlap} a factor $W_i$ next to such a derivative can be
replaced by $\sum_j[p_j^2]W_j$. Then differentiate the partition
identity. We obtain
\begin{equation}\label{eq:almost}
 D_v^2Q\equiv\sum_i[p_i^2U(\cdot,v)]_i+
 \sum_i[p_i]_i^2 v^\top[\chi_i(R+C_b G)]_i v .
\end{equation}
In the first sum take brackets of $p_iT$ in \eqref{eq:kernel} before
forming the squares. We work on the fixed $y$-ball in
Lemma~\ref{lem:band}, absorbing the omitted tail in the full-box
approximation error. Integration against the positive matrix $D^2g(y)$
gives a sum of squares, equivalent to the displayed term by the
full-box estimates. This argument works even if the Hessian of the
data is singular.

\subsection{Recovering a positive matrix under convolution}
The remaining matrix in \eqref{eq:almost} is dominated by the barrier
only near $K$. We need to reproduce its angular frequencies while
keeping the mass of the reproducing kernel bounded. Use normalized
Haar measure on the circle. For a nonzero, nonnegative, smooth even
bump $a$ supported in $[-1,1]$ put
\[
 W_M(\theta)=\frac{\sum_k a(k/M)e^{ik\theta}}{(\sum_k a(k/M)^2)^{1/2}},
 \qquad J_M=W_M^2,\qquad
 j_M(u)=\frac{\sum_l a(l/M)a(l/M-u)}{\sum_l a(l/M)^2}.
\]
Then $\widehat J_M(k)=j_M(k/M)$. The denominator is comparable to
$M$ for $M$ large. Since $j_M(0)=1$ and all fixed derivatives are
uniformly bounded, $j_M\ge1/2$ on a fixed interval about zero.
Choose a smooth even $\xi$ supported there and equal to one near zero.
Let $L_M$ have multipliers $\xi(k/M)/j_M(k/M)$ there and zero
elsewhere. For every fixed $r$ and circle distance $s$ to zero,
\[
 |W_M(\theta)|\lesssim_r M^{1/2}(1+Ms)^{-r},\qquad
 |L_M(\theta)|\lesssim_r M(1+Ms)^{-r}.
\]
Multiplication by $(1-e^{i\theta})^r$ takes $r$ differences of the
coefficients, each difference costing $O(M^{-1})$. Thus $\int L_M=1$
and $\|L_M\|_1\lesssim1$ although $L_M$ may change sign. Use tensor
products in $d$ variables with the same notation.

Choose $M$ a sufficiently large fixed multiple of $m$ rounded up, so
that $J_M*L_M$ reproduces every frequency used in Lemma~\ref{lem:band}.
For a fixed patch let
\[
 B_i(\theta)=\bigl(\chi_i(R+C_bG)\bigr)(x_i(\theta)),\qquad
 D_i=L_M*B_i .
\]
Then $J_M*D_i$ is a bracket of $B_i$ and $\|D_i\|_\infty\le m^C$.
Write $y=x_i(\phi)$. First suppose $|y-a_i|\le7\rho/2$ and
$\dist(y,K)\le e$. Put $\ell=t m^\beta$. In the angular window
$|\theta-\phi|_\infty\le2\ell$ the physical points stay in the
$4\rho$ ball and in $K+2eB$. For the first inclusion, the entire
angular segment has image within $O(m^{1/20}\ell)=o(\rho)$ of $y$.
We can thus use Lemma~\ref{lem:angular} throughout that segment.
For the second inclusion, a support of slack at most $10e$
at $y$ changes by at most
\[
 C\bigl(m^{-5\beta}\ell+m^{1/20}\ell^2\bigr)=o(e)
\]
by Lemma~\ref{lem:angular}. For larger slack start the estimate where
it first drops to $10e$ on the angular segment. Moreover $\chi_i=1$
and $G(x_i(\theta))=G(y)+o(1)$ by \eqref{eq:smoothdata}. Outside the
window the absolute mass of $L_M$ is rapidly decreasing. Thus
\[
 v^\top D_i(\phi)v\ge
 (C_b-C\|L_M\|_1)v^\top G(y)v-o(1)|v|^2 .
\]
Here the barrier term uses the signed integral one, whereas the
$R$ term uses the absolute integral and \eqref{eq:barrier}. Fixing
$C_b$ sufficiently large gives $D_i(\phi)\succeq0$.

All the regions of centers used here are invariant under coordinate
sign changes of $\phi$, as is $D_i$. The sign average of
$J_M(\theta-\phi)$ equals
\[
 \sum_{S\subseteq\{1,\ldots,d\}}
 w_{S,\phi}(\cos\theta)^2\prod_{j\in S}\sin^2\theta_j .
\]
This is the decomposition of the translated $W_M$ into its even and
odd parts in each variable, followed by squaring and averaging.
The identity $\sin(k\theta)=\sin\theta\,U_{k-1}(\cos\theta)$, with
$\|U_{k-1}\|_\infty\le k$ for the Chebyshev polynomial of the second
kind, bounds $\|w_{S,\phi}\|_\infty$ by $C_d M^{d/2+|S|}$. Replace
$p_i(x_i(\theta))\prod_{j\in S}|\sin\theta_j|$ by a bracket before
squaring. The cutoff keeps the support away from all endpoints by
the chart margins, so the angular derivative estimates apply.
For the centers just considered, the second sum of \eqref{eq:almost}
therefore contributes a sum of squares modulo $\equiv$.

\subsection{Discarding the other centers}
If $|y-a_i|>7\rho/2$, the product of the sign-averaged kernel with
$[p_i]_i^2$ is rapidly decreasing on the whole cube. Indeed the map
$\theta\mapsto x_i(\theta)$ has Lipschitz constant $O(m^{1/20})$,
whereas the physical separation on the cutoff support is at least
$\rho/2$. It remains to treat $|y-a_i|\le7\rho/2$ with $\dist(y,K)>e$.
A supremum estimate on $K$ alone would be insufficient here.

Let $u$ point from the nearest point of $K$ toward $y$, with $|u|=1$.
Then $s_u(y)<-e$. Set $r(x)=s_u(x)/(2d+3)$ and introduce an
independent coordinate $z=(1-\cos\zeta)/2\in[0,1]$. Choose a smooth
even cutoff $\chi$ equal to one on the windows of radius $\ell$
about all sign copies of $\phi$, zero outside the doubled windows,
with derivatives $O_j(\ell^{-j})$. One minus the product of complementary
cutoffs suffices. On its support $s_u(x_i(\theta))<-e/2$ by the same
angular estimate. Consider, with zero extension,
\[
 \frac{\chi(\theta)}{z-r(x_i(\theta))}.
\]
The denominator is at least $c_d(z+e)$. Its first derivatives divided
by itself are $O(m^{1-4\beta}+e^{-1/2})$ by Lemma~\ref{lem:angular}
and $|dz/d\zeta|\le\sqrt z$. At orders $j\ge2$ the ratios are
$O_j(m^{1/20}/e)$, and $m^{1/20}/e\le m^{j(1-\beta)}$.
Writing $H=z-r(x_i(\theta))$, every order-$j$ derivative of $1/H$
is a sum of terms
\[
 C H^{-1}\prod_{\nu=1}^k
       \frac{\partial^{\alpha_\nu}H}{H},
 \qquad |\alpha_\nu|\ge1,\quad \sum_\nu|\alpha_\nu|=j .
\]
Since $H^{-1}\lesssim m^{1+\beta}$ and $\ell^{-1}=m^{1-\beta}$,
the derivative bound for $\chi/H$ is $O_j(m^{1+\beta+j(1-\beta)})$.
This gives a bracket on the whole product cube.

Multiply the bracket by $z-r(x_i(\theta))$, the sign-averaged kernel
and $[p_i]_i^2$. The result differs from the localized kernel times
$[p_i]_i^2$ by a rapidly decreasing error on the entire product, since
the kernel decays rapidly off the inner windows. Now substitute
$x_i=x$ and $z=r(x)$, admissible because $0\le r\le1$ on $K$.
The first factor vanishes exactly. This proves equivalence to zero.
The estimates are uniform and the choices are measurable by continuity
of nearest-point projection.

Finally integrate in $\phi$ and sum in $i$. Equation~\eqref{eq:almost}
gives a sum of squares up to a symmetric error of rapidly decreasing
mass. Lemma~\ref{lem:repair} corrects it by adding a potential of rapidly
decreasing height. The degree is $O_d(m)$ throughout. Since $Q$ agrees
with $F+C_b b$ on $K$ up to a rapidly decreasing error, the estimates
of Section~\ref{sec:geometry} and the initial normalization prove
Theorem~\ref{thm:main}.

\section{Integral norms}\label{sec:integral}

We prove Theorem~\ref{thm:integral}. We shall use a single polynomial
for all $1\le p\le\infty$. In this construction the averaging kernel
is radial. To control the part of the average outside $K$, we extend
an interior smoothing by its supporting planes. A maximizing plane
may touch the smoothed function far from the point of evaluation.
We shall integrate along rays from the points of contact. A partition
into convex cells will let us sum these estimates without any
multiplicity factor.

By John's theorem we may first suppose $B\subset K\subset dB$.
Let $m\ge16$ be an integer, and put
\[
 t=1/m,\qquad W_p=\omega_{2,p}(f,t;K),\qquad
 L_p=\min\{p,\log(em)\}.
\]
We seek degree $O_d(m)$ and error $O_d(L_pW_p)$. Throughout this
section the constants are independent of $p,m,f$ and the normalized
body. We indicate dependence on an auxiliary radius $R$ until it is
fixed in terms of $d$. We use $1/\infty=0$. The norm $\|\cdot\|_p$
uses Lebesgue measure on the indicated set and we write
the second difference in centered form,
\[
 \delta_h^2 f(x)=\Delta_h^2 f(x-h)=f(x+h)-2f(x)+f(x-h).
\]

We shall use the subdivision inequality
\begin{equation}\label{int:subdivide}
 \omega_{2,p}(f,bt;K)\le \lceil b\rceil^2 W_p,\qquad b\ge1 .
\end{equation}
Indeed, for $j=\lceil b\rceil$ and $|h|\le bt$ we have
\[
 \delta_h^2 f(x)=
 \sum_{i,k=0}^{j-1}
 \delta_{h/j}^2 f\bigl(x+(i+k+1-j)h/j\bigr)
\]
by telescoping twice. The subsegments are admissible by convexity,
and translating the set of centers preserves its volume.

\subsection{Interior smoothing and a reference plane}
Write $K_{-\rho}=\{a:a+\rho B\subset K\}$. Fix an even smooth probability
density $\varphi$ compactly supported in the open ball of radius $1/2$,
and set $\Phi=\varphi*\varphi$. Subscripts on densities denote
dilations, so $\varphi_t(y)=t^{-d}\varphi(y/t)$. The functions
\[
 G=\varphi_t*f,\qquad H=\varphi_t*G=\Phi_t*f
\]
are smooth and convex on neighborhoods of $K_{-t/2}$ and $K_{-t}$,
respectively. All convolutions here use only points of $K$.
Put $M(y)=\|D^2G(y)\|_{\mathrm{op}}$ on $K_{-t/2}$ and zero elsewhere.
Evenness gives
\[
 \partial_{ij}G(a)=\frac12\int
     \partial_{ij}\varphi_t(y)\delta_y^2 f(a)\,dy .
\]
Using the corresponding formula for the error of convolution by an
even probability density, Minkowski's inequality and
\eqref{int:subdivide}, we get
\begin{equation}\label{int:smooth}
 t^2\|M\|_{L^p(\R^d)}
 +\|H-f\|_{L^p(K_{-t})}
 +\|\Phi_{2t}*f-f\|_{L^p(K_{-2t})}\le C_d W_p .
\end{equation}

For a fixed $A\ge1$, to be chosen large enough in terms of $d,R$, let
\[
 U=D^2H,\qquad
 M_\rho(Y)=\sup_{\substack{a\in K_{-t}\\ |a-Y|\le A\rho}}
                     \|U(a)\|_{\mathrm{op}}\qquad(\rho\ge t),
\]
with an empty supremum set equal to zero. The second smoothing gives
\begin{equation}\label{int:sup}
 \|M_\rho\|_{L^p(\R^d)}
   \le C_{d,A}(\rho/t)^{d/p}\|M\|_{L^p(\R^d)},\qquad
 \sup_{K_{-t}}\|U\|_{\mathrm{op}}\le C_dt^{-d/p}\|M\|_{L^p(\R^d)} .
\end{equation}
In fact Jensen's inequality bounds $M_\rho(Y)^p$ for finite $p$ by
$C_dt^{-d}\int_{|y-Y|\le(A+1)\rho}M(y)^p\,dy$. Integrating in $Y$
proves the first estimate, and using the full integral in $y$ proves
the second. For $p=\infty$ both follow by averaging.

Choose a compact convex body $\mathcal C$ with smooth boundary such that
\[
 (1-4t)K\subset\mathcal C\subset(1-3t)K.
\]
To construct it, convolve the gauge $\inf\{s>0:x\in sK\}$ with a
smooth probability density of radius $t/4$ and take the sublevel
$1-7t/2$. The gauge is $1$-Lipschitz by subadditivity and $B\subset K$,
so the convolution changes it by at most $t/4$. Its gradient on the
level is nonzero by convexity and the smaller value at zero.
In particular $B/2\subset\mathcal C$ and
$\mathcal C+2tB\subset K_{-t}$. Put
\[
 c_x=(1-4t)x,\qquad
 \ell_a(Y)=H(a)+\nabla H(a)\cdot(Y-a),\qquad
 g(Y)=\max_{a\in\mathcal C}\ell_a(Y).
\]
Then $g$ is convex and globally Lipschitz, and $g=H$ on $\mathcal C$.

\begin{lemma}\label{int:reference}
The plane at $c_x$ satisfies
\[
 \|f(x)-\ell_{c_x}(x)\|_{L^p(x\in K)}\le C_d W_p .
\]
\end{lemma}

\begin{proof}
Set $c'_x=(1-8t)x$. The expression
$f(x)-2H(c_x)+(\Phi_{2t}*f)(c'_x)$ is the average of
$\delta_h^2 f(x+h)$ for $h=y-4tx$, with $y$ of density $\Phi_t$.
Indeed $x+h=c_x+y$ and $x+2h=c'_x+2y$ both belong to $K$.
For each $x$ change variables from $y$ to $h$. The absolute value
of the average is bounded by
\[
 C_d t^{-d}\int_{|h|\le(1+4d)t}
   \mathbf{1}_{\{x+2h\in K\}}|\delta_h^2 f(x+h)|\,dh ,
\]
where inadmissible differences are set to zero. Minkowski's inequality
and \eqref{int:subdivide} bound its norm by $C_dW_p$.
This change of variables keeps the step fixed when taking the norm.

Since $c'_x\in K_{-2t}$ and $1-8t\ge1/2$, \eqref{int:smooth} allows us
to replace $(\Phi_{2t}*f)(c'_x)$ by $H(c'_x)$ at cost $C_dW_p$.
Taylor's formula on $[c_x,c'_x]$ bounds the norm of
$2H(c_x)-H(c'_x)-\ell_{c_x}(x)$ by
$C_dt^2\|U\|_{L^p(K_{-t})}$. Each intermediate dilation has determinant
at least $2^{-d}$. The last bound is at most $C_dW_p$ by
\eqref{int:smooth} and averaging.
\end{proof}

\subsection{Integration from the points of contact}

\begin{lemma}\label{int:exterior}
Fix $R\ge4d$. For $|z|\le2R$ and $r=t+|z|$ we have
\begin{equation}\label{int:translated}
 \|g(x+z)-\ell_{c_x}(x+z)\|_{L^p(x\in K)}
 \le C_{d,R} L_p(r/t)^{2d+1} W_p .
\end{equation}
\end{lemma}

\begin{proof}
Write $Y=x+z$, so $|Y-c_x|\le C_d r$. First take $1\le p<\infty$.
We prove the bound
\begin{equation}\label{int:target}
 C_{d,R}p\,r^2(r/t)^{(2d-1)/p}\|M\|_{L^p(\R^d)}
\end{equation}
for the left side. We may assume $U$ positive definite on $K_{-t}$.
Indeed, add $\varepsilon |x|^2$ to $H$ and use
$M+2\varepsilon\mathbf{1}_{K_{-t/2}}$ in \eqref{int:sup}. The constants below
are independent of $\varepsilon$. At fixed $t$, the planes and their
maxima converge uniformly on bounded sets as $\varepsilon\downarrow0$.
For $Y\in\mathcal C$, Taylor's formula bounds the difference by
$C_d r^2 M_r(Y)$, giving \eqref{int:target} by \eqref{int:sup}.

\medskip
\noindent\emph{Visible points of contact.}
For $Y\notin\mathcal C$ every maximizing point $a$ belongs to
$\partial\mathcal C$. Indeed, the gradient in the variable $a$ is
$U(a)(Y-a)$, which is nonzero and must point along the outward unit
normal $n_a$. Positive definiteness gives $n_a\cdot(Y-a)>0$.
We call such a boundary point visible from $Y$.

Take a finite net of unit vectors of mesh $1/(16(d+2R))$. Partition
the exterior points measurably by choosing a vector $v$ within this
distance of $Y/|Y|$, using the first eligible vector in a fixed order.
For each chosen $v$ and every unit normal $n$ strictly separating
$Y$ from $\mathcal C$ we have
\[
 n\cdot Y>\max_{a\in\mathcal C} n\cdot a\ge1/2,
 \qquad n\cdot v\ge c_{d,R}>0.
\]
Let $\pi$ project orthogonally onto $v^\perp$ and write $h$ for the
upper boundary height of $\mathcal C$ in direction $v$ over the
interior of $\pi\mathcal C$. The graph is smooth since a horizontal
normal would support the projection at an interior point.
Every visible point belongs to this graph. Otherwise it would either
be below the upper boundary or admit a horizontal normal at the
edge of the projection, contradicting $n_a\cdot v>0$ and uniqueness
of the normal.

Since $|\pi Y|\le1/16$, the point $\pi Y$ at height zero belongs to
the interior of $\mathcal C$. Thus $Y$ lies above
$\gamma_Y=\pi Y+h(\pi Y)v$. The normal there strictly separates $Y$,
and its support violation is at most $\dist(Y,\mathcal C)$. We obtain
\begin{equation}\label{int:gap}
 0<Y\cdot v-h(\pi Y)\le C_0 r,\qquad C_0=C_{d,R}\ge1.
\end{equation}
Both $\gamma_Y$ and $c_x$ are within $C_{d,R}r$ of $Y$. Integrating
the gradient $U(a)(Y-a)$ along their segment gives
\[
 |\ell_{\gamma_Y}(Y)-\ell_{c_x}(Y)|
 \le C_{d,R}r^2 M_r(Y),
\]
taking $A$ large enough in \eqref{int:sup}. It remains to bound
$g(Y)-\ell_{\gamma_Y}(Y)$.

\medskip
\noindent\emph{A finite partition.}
Choose finite nets $\{a_i\}$ of distinct points in $\partial\mathcal C$
with mesh tending to zero. For one such net set
\[
 g_*(Y)=\max_i\ell_{a_i}(Y),\qquad
 V_i=\{Y:g_*(Y)=\ell_{a_i}(Y)\}.
\]
The convex cell $V_i$ contains $a_i$, since every plane lies below $H$
there. The gradients of distinct planes differ by strict convexity,
so ties have measure zero. At each fixed exterior $Y$ we have
$g_*(Y)\to g(Y)$. Moreover, every maximizing $a_i$ is visible from
$Y$ for all sufficiently fine nets. Otherwise a convergent subsequence
of nonvisible maximizers would give a nonvisible maximizer in the limit,
by continuity of the normal. We can therefore estimate
$(\ell_{a_i}(Y)-\ell_{\gamma_Y}(Y))_+$ on the part of each cell with
$a_i$ visible, put it equal to zero elsewhere in the cell, and apply
Fatou's lemma after summing the integrals.

\medskip
\noindent\emph{Comparison on a ray.}
Fix $v$, a cell with point of contact $a=a_i$, and a unit vector $w$.
Put $Y_u=a+uw$. Suppose $Y_s$, $s>0$, is in the chosen exterior
piece of $V_i$ and $a$ is visible from $Y_s$. The segment $0\le u\le s$
stays in $V_i$. Its projection stays inside the domain of $h$. Write
\[
 \gamma(u)=\pi Y_u+h(\pi Y_u)v,\qquad
 \delta(u)=Y_u\cdot v-h(\pi Y_u).
\]
By concavity of $h$, the function $\delta$ is convex, with
$\delta(0)=0$ and $\delta'(0)=n_a\cdot w/(n_a\cdot v)>0$. Hence
\begin{align}
 0\le\delta(u)&\le(u/s)\delta(s),\notag\\
 Y_s-\gamma(u)&=(s-u)\gamma'(u)+\lambda_s(u)v,\notag\\
 0\le\lambda_s(u)&=\delta(u)+(s-u)\delta'(u)
                    \le\delta(s)\le C_0r .\label{int:ray}
\end{align}
For $d=1$ the projected space consists of a point and $\gamma$ is
constant.

Take $\beta=t/(2C_0r)$ and $b=\gamma(\beta s)$. The affine difference
$\ell_a-\ell_b$ is nonnegative at $a$. Since
$|Y_{\beta s}-b|\le t/2$ and $\mathcal C+2tB\subset K_{-t}$, this gives
\begin{equation}\label{int:early}
 \begin{aligned}
 \ell_a(Y_s)-\ell_b(Y_s)
 &\le\beta^{-1}(\ell_a-\ell_b)(Y_{\beta s})\\
 &\le\beta^{-1}(H-\ell_b)(Y_{\beta s})
 \le C\beta^{-1}t^2 M_t(Y_{\beta s}).
 \end{aligned}
\end{equation}
Here, as below, $M_t$ denotes the local supremum in \eqref{int:sup}.

For the rest of the segment put
\[
 P(u)=\gamma'(u)^\top U(\gamma(u))\gamma'(u),\qquad
 T(u)=v^\top U(\gamma(u))v .
\]
Differentiation and \eqref{int:ray} give
\[
 \frac{d}{du}\ell_{\gamma(u)}(Y_s)
 =(s-u)P(u)+\lambda_s(u)\gamma'(u)^\top U(\gamma(u))v .
\]
The mixed term without $\lambda_s$ has absolute value at most
$\sqrt{P(u)T(u)}$. Thus when $P(u)>0$ the derivative can be
negative only for
\[
 s-u\le l(u),\qquad l(u)=C_0 r\sqrt{T(u)/P(u)} .
\]
For $P(u)=0$ the derivative vanishes and we set $l(u)=1$.
For $P(u)>0$ we have
$C_0r\sqrt{P(u)T(u)}=(C_0r)^2T(u)/l(u)$. Thus
\begin{equation}\label{int:late}
 \ell_b(Y_s)-\ell_{\gamma(s)}(Y_s)
 \le (C_0 r)^2\int_{\beta s}^{s}
       \frac{T(u)}{l(u)}\mathbf{1}_{\{s-u\le l(u)\}}\,du .
\end{equation}

\medskip
\noindent\emph{Summing the rays.}
The interval length $l(u)$ depends only on $u$ once $a,w,v$ are
fixed. This permits a one-dimensional maximal estimate. Use the set
\[
 I=\{u>0:Y_u\in V_i,\ \pi Y_u\in\operatorname{int}(\pi\mathcal C),
                      \ 0\le\delta(u)\le C_0r\},
\]
which contains $(0,s]$ by \eqref{int:ray}. Define $T,l$ on $I$ by the
same graph formulas, set $l=1$ outside $I$, and extend
$F(u)=u^{(d-1)/p}T(u)$ by zero from $I$ to $\R$.
Multiplying \eqref{int:late} by $s^{(d-1)/p}$ and using $s/u\le1/\beta$
in the integral bounds the resulting right side by
\[
 (C_0r)^2\beta^{-(d-1)/p}
 \int_\R \frac{F(u)}{l(u)}\mathbf{1}_{\{0\le s-u\le l(u)\}}\,du .
\]
The integral operator has $L^p(\R)$ norm at most $Cp$. Its adjoint
averages over $[u,u+l(u)]$, so it contracts $L^\infty$ and is dominated
in absolute value by twice the centered Hardy--Littlewood maximal
function of the absolute input. For $q=p/(p-1)>1$ the weak $(1,1)$
bound applied to $|a_0|\mathbf{1}_{\{|a_0|>\lambda/2\}}$, followed by integration
of the distribution function, gives
\[
 \|\mathcal M a_0\|_q^q\le C2^q\frac{q}{q-1}\|a_0\|_q^q .
\]
This gives the asserted norm by duality, including $p=1$ by the
contraction.

On $I$, $T(u)\le M_r(Y_u)$. In polar coordinates with center $a_i$
in the $i$th cell, and with surface area $dw$ on the unit sphere,
\[
 \sum_i\int_{S^{d-1}}\int_I u^{d-1}T(u)^p\,du\,dw
 \le\sum_i\int_{V_i} M_r(Y)^p\,dY=\|M_r\|_{L^p(\R^d)}^p .
\]
In dimension one this is integration on the two half-lines.
The enlargement of the input interval to $I$ has kept every point
in its own cell. In \eqref{int:early} the map
$Y_s\mapsto Y_{\beta s}$ also stays in the same cell and has
Jacobian $\beta^d$. Consequently the two bounds
\eqref{int:early} and \eqref{int:late} have respective norms at most
\[
 C\beta^{-1-d/p}t^2\|M_t\|_{L^p(\R^d)},\qquad
 C_{d,R}p\,r^2\beta^{-(d-1)/p}\|M_r\|_{L^p(\R^d)} .
\]
By \eqref{int:sup} both are bounded by \eqref{int:target}.
Sum over the fixed finite set of $v$, pass to the limit in the nets,
and let $\varepsilon\downarrow0$. Together with \eqref{int:smooth}
this proves \eqref{int:translated} for $p\le\log(em)$.

\medskip
\noindent\emph{The logarithmic bound.}
For $\log(em)\le p\le\infty$ we have
\[
 M_*=\sup_{\mathcal C}\|U\|_{\mathrm{op}}
   \le C_dt^{-2-d/p}W_p\le C_dt^{-2} W_p
\]
by \eqref{int:smooth}--\eqref{int:sup}. For $a,b\in\mathcal C$,
put $D_{ab}=H(b)-\ell_a(b)\ge0$, $l=|b-a|$. Then
\begin{equation}\label{int:gradient}
 |\nabla H(b)-\nabla H(a)|
 \le M_*t+\sqrt{M_*D_{ab}\log\max(1,l/t)} .
\end{equation}
If $l\le t$ the first term suffices. Otherwise put $e=(b-a)/l$
and integrate $U(a+ue)e$ along the chord. The last length $t$ costs
at most $M_*t$. On the rest use $|Ue|^2\le M_* e^\top Ue$ and
Cauchy--Schwarz with weights $l-u$ and $(l-u)^{-1}$. The integral
of $(l-u)e^\top U(a+ue)e$ on the full chord is exactly $D_{ab}$,
which gives \eqref{int:gradient}.

Now take $b=c_x$ and use
\[
 \ell_a(Y)-\ell_b(Y)
 =-D_{ab}+(\nabla H(a)-\nabla H(b))\cdot(Y-b).
\]
Since $|Y-b|\le C_dr$ and $l\le2d$, maximizing the bound in
\eqref{int:gradient} after this substitution over $D_{ab}\ge0$
gives $\ell_a(Y)-\ell_b(Y)\le C_d M_*r^2\log(em)$.
Take the maximum over $a$ and use $|K|\le |dB|$ to finish the proof.
\end{proof}

\subsection{A polynomial square and a boundary correction}
For a radial correction to obtain global convexity see Shvedov
\cite[proof of Theorem~2]{Shvedov} and Bondarenko, Prymak and
Shevchuk \cite[Section~3]{BPS}. Here we need a sum of squares.
The convolution below is over a fixed ball. Differentiating twice
will produce boundary integrals. We choose a square kernel with a
high order zero at the radius of that ball so that the boundary
polynomials have small coefficients.

Subtract $\ell_0$ from $f,g$ and all reference planes, keeping the
same notation for the differences. Set
\[
 B_g=\sup_{(R+1)B}|g|+\operatorname{Lip}(g).
\]
After subtraction, every plane has slope of size at most
$d\sup_{\mathcal C}\|U\|_{\mathrm{op}}$ by integration from zero.
The values at the points of contact satisfy the analogous bound with
a further factor $d$. Thus for all $p$,
\begin{equation}\label{int:growth}
 B_g+\sup_{\substack{a\in\mathcal C\\ |Y|\le d+2R}}|\ell_a(Y)|
   \le C_{d,R}t^{-2-d/p} W_p .
\end{equation}

Fix an integer $q>(3d+1)/2$ depending only on $d$ and put
$J=(2q+10)m$. With $T_j(\cos\theta)=\cos(j\theta)$ define
\[
 \begin{aligned}
 F_m(u)&=
 \left[\frac{T_{2m+1}(\sqrt u/2)}
             {(2m+1)\sqrt u/2}\right]^{2q}
       \big[(1-u)(1-u/4)^4\big]^{2m},\\
 S_m(z)&=Z_m^{-1} F_m(|z|^2/R^2),\qquad
 Z_m=\int_{2RB} F_m(|z|^2/R^2)\,dz .
 \end{aligned}
\]
The quotient at zero is taken by continuity. By the recurrence
$T_{j+1}(s)=2sT_j(s)-T_{j-1}(s)$, with $T_0=1,T_1=s$, this quotient
is a polynomial of degree $m$ in $u$. Thus $S_m$ is a polynomial
square of degree at most $2J$.

For $0\le u\le4$, put $\sqrt u/2=\sin\theta$, $0\le\theta\le\pi/2$.
Then $T_{2m+1}(\sin\theta)=(-1)^m\sin((2m+1)\theta)$.
The sine addition formula gives $|\sin(k\theta)|\le k|\sin\theta|$
by induction. Hence the absolute quotient is at most
$\min(1,2/((2m+1)\sqrt u))$ and is bounded below by a positive constant
for $u\le c/m^2$ with fixed small $c$. The second base has modulus
at most one on $[0,4]$, and at most a fixed number below one on
$[9/16,4]$. Indeed on $[1,4]$ the maximum of $(u-1)(1-u/4)^4$
is $(3/5)^5$, attained at $8/5$. On $[0,c/m^2]$ its $2m$-th power
is bounded below by a positive constant. It follows by integration
in polar coordinates that $Z_m\asymp_d(R/m)^d$ and
\begin{equation}\label{int:moments}
 \begin{aligned}
 \int_{2RB}(1+|z|/t)^{2d+1}S_m(z)\,dz&\le C_{d,R},\\
 \int_{R-d\le |z|\le2R} S_m(z)\,dz&\le C_d m^d e^{-cm}.
 \end{aligned}
\end{equation}
For the first bound use $2q>d+(2d+1)$ after rescaling by $R/m$.
For the second, $R\ge4d$ gives $(R-d)^2/R^2\ge9/16$.

Consider the polynomial
\[
 Q(x)=\int_{RB}g(y)S_m(x-y)\,dy .
\]
The full integral of $\ell_{c_x}(x+z)S_m(z)$ over $2RB$ is
$\ell_{c_x}(x)$ by evenness. For $x\in K$ the actual domain
$RB-x$ contains $(R-d)B$ and is contained in $2RB$. By
\eqref{int:growth} and \eqref{int:moments} the omitted affine
integral costs at most $C_{d,R}m^{2d+2} e^{-cm} W_p$ in norm.
For the remaining difference apply Minkowski's inequality and
Lemma~\ref{int:exterior} at each fixed $z$. The indicator of
$x+z\in RB$ only restricts the norm. The first bound in
\eqref{int:moments} and Lemma~\ref{int:reference} yield
\begin{equation}\label{int:Q}
 \|Q-f\|_{L^p(K)}\le C_{d,R}L_p W_p .
\end{equation}

\begin{lemma}\label{int:correction}
There is a number $\varepsilon_m\ge0$ independent of $p$ such that
\[
 Q(x)+\varepsilon_m\left(\frac{|x|^2}{2}
                       +\frac{|x|^{2J+2}}{2J+2}\right)
\]
is SOS-convex on $\R^d$, and
\begin{equation}\label{int:epsilon}
 \varepsilon_m\le C_{d,R}m^{d+1} C_d^m R^{1-2m} B_g .
\end{equation}
The base $C_d$ is independent of $R$.
\end{lemma}

\begin{proof}
Convolve $g$ with a smooth nonnegative probability density of radius
$\eta<1$, giving a smooth convex function $g_\eta$. Its absolute
value and gradient norm on $RB$ are bounded by $B_g$. Write $Q_\eta$
for the corresponding polynomial. With $\nu$ the outward unit normal
and $d\sigma$ surface area, integration by parts twice gives
\[
 \begin{aligned}
 \partial_{ij} Q_\eta(x)
    &=\int_{RB} \partial_{ij} g_\eta(y) S_m(x-y)\,dy+E_{ij}(x),\\
 E_{ij}(x)
    &=\int_{\partial(RB)}
     \big[g_\eta(y)\nu_i\partial_{y_j} S_m(x-y)
       -\partial_i g_\eta(y)\nu_j S_m(x-y)\big]\,d\sigma(y).
 \end{aligned}
\]
The quadratic form of the interior matrix in $v$ is SOS. Indeed,
write $S_m(x-y)=(\sum_{|\alpha|\le J}b_\alpha(y)x^\alpha)^2$.
In the basis $x^\alpha v_i$ the integrand has Gram matrix
$[b_\alpha(y)b_\beta(y)\partial_{ij}g_\eta(y)]_{\alpha i,\beta j}$,
which is positive semidefinite by convexity of $g_\eta$.
Integration preserves this positivity.

For $y=R\theta$, $|\theta|=1$, put $w=x/R$. In the kernel the argument
of $F_m$ is then $u=1-2\theta\cdot w+|w|^2$. The sum of the absolute
coefficients of $F_m(u)$ in $w$ is at most $C_d^m$, uniformly in
$\theta$. To see this, the coefficient sum norm is submultiplicative.
The recurrence gives a bound $3^j$ for $T_j$, and dividing the odd
polynomial by its variable and substituting $\sqrt u/2$ in the
resulting even polynomial does not increase this norm. The fixed
powers and the damping polynomial therefore cost at most $C_q^m$.
Substitute $u=1-2\theta\cdot w+|w|^2$, whose coefficient sum norm is
bounded in terms of $d$, and use $\deg F_m\le J$.

The factor $(1-u)^{2m}$ makes every term have degree at least $2m$
in $w$. Since $\partial_{y_j}S_m(x-y)=-\partial_{x_j}S_m(x-y)$,
a derivative costs at most $2J/R$ in the coefficient sum before
rescaling $w$, and lowers the minimum degree by at most one.
Substitution of $w=x/R$ now gains at least $R^{-(2m-1)}$.
Including $Z_m^{-1}$ and surface area, we obtain
\[
 \sum_{i,j,\gamma}|[x^\gamma]E_{ij}|
       \le C_{d,R}m^{d+1} C_d^m R^{1-2m} B_g .
\]
Choose the right side as $\varepsilon_m$, uniformly in $\eta$.

For $|\alpha|\le J$ the polynomial
$1+|x|^{2J}-x^{2\alpha}$ is SOS. Indeed,
$1+s^J-s^{|\alpha|}$ is nonnegative on $s\ge0$. Upon substituting
$s=z^2$ it is a sum of univariate squares, since real roots of a
nonnegative polynomial have even multiplicity, conjugate roots pair
to give sums of two squares, and products of sums of squares are
sums of squares. Averaging the representations at $z$ and $-z$
expresses the original polynomial as a sum of squares in $s$ plus
$s$ times another such sum. Substitute $s=|x|^2$ and add
$|x|^{2|\alpha|}-x^{2\alpha}$, which is SOS by the multinomial formula.

Write $B_J=1+|x|^{2J}$. For $|\gamma|\le2J$ split
$\gamma=\alpha+\beta$ with $|\alpha|,|\beta|\le J$. Then
\[
 \begin{aligned}
 B_J|v|^2\pm x^\gamma v_i v_j
  &=\tfrac12(x^\alpha v_i\pm x^\beta v_j)^2\\
  &\quad+\tfrac12(B_J|v|^2-x^{2\alpha}v_i^2)
       +\tfrac12(B_J|v|^2-x^{2\beta}v_j^2)
 \end{aligned}
\]
is SOS, also when $i=j$. Summing with the absolute coefficients
gives $\varepsilon_m B_J|v|^2+v^\top E v$ SOS. The Hessian form of
the displayed correction in the lemma, apart from the multiplier
$\varepsilon_m$, is
\[
 B_J|v|^2+2J|x|^{2J-2}(x\cdot v)^2 .
\]
This proves the assertion for $Q_\eta$.

As $\eta\downarrow0$, $Q_\eta$ converges coefficientwise to $Q$.
Apply the closedness argument of Lemma~\ref{lem:repair} in the
fixed basis $x^\alpha v_i$, $|\alpha|\le J$, to conclude.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral}]
Fix $R\ge4d$ large enough that $C_d d^{4q+20}/R^2<1/2$, using the
base in \eqref{int:epsilon}. By \eqref{int:growth} the correction
in Lemma~\ref{int:correction} costs at most $C_d W_p$ on $K$, even
after multiplication by $d^{2J+2}$ and the volume factor.
Adding it to $Q$ and restoring the affine function $\ell_0$ gives
degree at most $2J+2$ and error at most $C_d L_p W_p$ by
\eqref{int:Q}. None of these choices depends on $p$.

Take $m=\lfloor n/(4q+22)\rfloor$ when this is at least $16$.
The degree is at most $n$, and \eqref{int:subdivide} compares the
step $1/m$ to $1/n$ with a dimensional constant. For the remaining
bounded degrees use the single affine function $\ell_0$ constructed
at $m=16$. Lemma~\ref{int:reference} and \eqref{int:growth} give
the required bound after the same subdivision.

Finally the linear part of the affine map from the normalized body
to the original body has norm at most $D/2$, since it sends the two
ends of every diameter of $B$ to points at distance at most $D$.
Every normalized step of length at most $1/n$ therefore maps to
an admissible step of length at most $D/n$ on the corresponding
set of centers. The common determinant factor cancels from the two
norms. The Hessian form of the transported polynomial is obtained
by affine substitution in position and linear substitution in the
direction variable, which preserves the sum of squares.
\end{proof}

\section{Removing a quadratic}\label{sec:relative}

A large positive quadratic can conceal substantial negative curvature
in the remainder of a convex function. Subtracting it before applying a
convex approximation theorem would therefore require a hypothesis on
the remainder. We shall instead preserve the curvature of the sum
while choosing the scale of approximation from the remainder alone.

\begin{theorem}\label{thm:relative}
Let $K\subset\R^d$ be a convex body of diameter $D$ and let $f$ be
continuous and convex on $K$. For every $\sigma>0$ and integer $m\ge2$
there is an SOS-convex polynomial $P$ such that
\[
 \deg P\le C_{d,\sigma}m^{1+\sigma},\qquad
 \|f-P\|_K\le C_{d,\sigma}
 \inf_{\deg q\le2}\omega_2(f-q,D/m;K).
\]
The infimum is over all real quadratics, including polynomials of lower
degree.
\end{theorem}

We derive the upper bound of Theorem~\ref{thm:power} from
Theorem~\ref{thm:relative}. We use the normalization $B\subset K\subset dB$
of Section~\ref{sec:geometry}. It suffices to prove the two estimates
there with steps $1/m$ and $1/n$. The affine map back to the original body has
linear part of norm at most $D/2$, and an affine change of variables
preserves an SOS Hessian by congruence.

\subsection{Two scales for differences}
We first explain the exponent $3/2$. A single quadratic removes the
large part of every short second difference. The Hessian of the
remaining smooth part can be of order $n^3$ in units of the third
modulus, so we take second differences at scale $n^{-3/2}$.

The next lemma also follows by applying the $K$-functional estimate
of Dekel \cite[Theorem~1.1]{Dekel} at order three and subtracting the
quadratic Taylor polynomial of the smooth approximant. We give a
direct proof to keep track of the admissible differences.

\begin{lemma}\label{rel:two}
For $B\subset K\subset dB$, $0<\delta\le1$ and $f\in C(K)$ there is a
polynomial $q$ of degree at most two such that for all $0<t\le1$,
\[
 \omega_2(f-q,t;K)
 \le C_d(1+t^2\delta^{-3})\omega_3(f,\delta;K).
\]
\end{lemma}

\begin{proof}
Write $\Omega=\omega_3(f,\delta;K)$. Take a smooth probability density
$\phi$ supported in $B/20$. Put $Y=y_1+y_2+y_3$,
$d\pi=\prod_{i=1}^3\phi(y_i)\,dy_i$ and $\tau=\delta/(10(d+1))$. Set
\[
 U_j(x)=\int f((1-j)x+jY)\,d\pi,\qquad
 U=3U_\tau-3U_{2\tau}+U_{3\tau}.
\]
The integrals use points a positive distance inside $K$ for
$j=\tau,2\tau,3\tau$. The difference $U-f$ is an average of third
differences with step $\tau(Y-x)$, hence $\|U-f\|_K\le\Omega$.

We claim that $\|D^3U\|_K\le C_d\delta^{-3}\Omega$. Write
$\Delta_u f(x)=f(x+u)-f(x)$, $c=(1-j)x$ and $u_i=jy_i$.
Differentiation of the convolution, once in each integration variable,
gives for unit vectors $v_i$
\[
 D_{v_1}D_{v_2}D_{v_3} U_j(x)
 =-\frac{(1-j)^3}{j^3}\int
  \Delta_{u_1}\Delta_{u_2}\Delta_{u_3}f(c)
  \prod_{i=1}^3(D_{v_i}\phi)(y_i)\,dy_i .
\]
Indeed, each differentiated density integrates to zero, which permits
the replacement of $f(c+\sum_i u_i)$ by the mixed difference. For
$A\subseteq\{1,2,3\}$ put $b_A=\sum_{i\in A}u_i$ and
$e_A=-\sum_{i\in A}u_i/i$. The mixed-difference identity of Djokovi\'c \cite{Dj} gives
\[
 \Delta_{u_1}\Delta_{u_2}\Delta_{u_3}f(c)
 =-\sum_{A\subseteq\{1,2,3\}}(-1)^{3-|A|}
       \Delta_{e_A}^3 f(c+b_A).
\]
In the expansion the displacement $b_A+k e_A$ is independent of
membership of $k$ in $A$ for $k=1,2,3$. These terms cancel in pairs,
leaving the mixed difference at $k=0$. All displacements have length
at most $6j/20$, and $|e_A|\le3j/20\le\delta$. Thus every point lies in
$(1-j)x+jB\subset K$. This proves the claim.

Choose $D^2q=D^2U(0)$. Integrating the third derivative along radii
bounds $\|D^2(U-q)\|_K$ by $C_d\delta^{-3}\Omega$. Two integrations on
a chord and the error $4\|f-U\|_K$ give the result.
\end{proof}

\begin{proof}[Upper bound of Theorem~\ref{thm:power} assuming Theorem~\ref{thm:relative}]
Use the normalized assertion of Theorem~\ref{thm:relative} with
$m=\max(2,\lceil n^{3/2}\rceil)$ and $\sigma=2\varepsilon/3$.
Lemma~\ref{rel:two} with $\delta=1/n$ and $t=1/m$ bounds the infimum,
since $t^2\delta^{-3}\le1$.
\end{proof}

\subsection{Bounding the part that enters the construction}
We return to the polar estimate of Section~\ref{sec:geometry} and
the correction of Section~\ref{sec:transfer}, now with different
scales and coordinate boxes. For the rest of this section put
\[
 t=m^{-1},\qquad h=t^2,\qquad a=1-h,\qquad L=\log m,\qquad
 0<\gamma<\min(1/4,\sigma/3).
\]
Fix $\gamma$ in terms of $\sigma$. Constants may depend on $d,\gamma$
and, in derivative estimates, on the order of differentiation.
The infimum with step $t$ is attained. We may omit affine terms of $q$
and test centered second differences at $0$ in each unit direction
with step $t$. This bounds $\|D^2q\|$ on any sublevel set, and the
objective is continuous. We prove the bound for any $q$.

Here is an elementary affine approximation fact. If the second
differences of a continuous function on a compact convex set are bounded
by $b$ at every scale, its distance to the affine functions is at most
$C_db$. On a segment the error from endpoint interpolation is at most
$b$, since its maximum absolute value $M$ satisfies $M\le b/2+M/2$ by
writing each point as a midpoint with one endpoint of the segment.
Consequently interpolation at a convex combination of $k$ points has
error at most $(k-1)b$. In the affine hull take a simplex of maximum
volume with vertices in the set. Every point $x$ has barycentric
coordinates of absolute value at most one, by replacing a vertex.
Move the negative terms to the side containing $x$ and divide by
the sum of the positive coordinates, which lies in $[1,d+1]$.
Applying the convex combination estimate on both sides to the function
minus its affine interpolant at the vertices proves the fact.

If $\omega_2(f-q,t;K)=0$, subdivision and this fact show that $f$ is
a convex quadratic and is itself SOS-convex. Otherwise divide $f,q$ by
this modulus and put $g=f-q$. Subdivision into $k$ equal steps bounds
$\omega_2(g,kt;K)$ by $k^2$ by summing $k^2$ translated second
differences. Absorbing an affine function into $q$ therefore gives
\begin{equation}\label{rel:res}
 \|g\|_K\le C m^2,\qquad
 D^2q\succeq -C m^2 I,\qquad
 |g(ax)-g(x)|\le C\quad(x\in K).
\end{equation}
The middle assertion follows from convexity of $f$ on $B$. For the
last one, adjacent increments of $g$ along the $m$ steps from $x$ to
$0$ differ by $O(1)$ and their mean is $O(m)$. The first increment is
therefore $O(m)$. On this first segment the error of linear
interpolation is $O(1)$, and $ax$ is a fraction $1/m$ of the way along
it. For comparison, Kaire and Prymak \cite[Theorem~1.6]{KP} obtain a
convex quadratic fit in terms of best uniform quadratic approximation.
For any bounded range of $m$ the polynomial $q+C m^2|x|^2$ now
suffices with a suitable constant. We work with large $m$.

Smooth $g$ at radius
$h/100$ with an even smooth probability density of compact support,
obtaining $g_0$ on $K_{-h/4}$. Evenness, \eqref{rel:res} and
differentiation of the kernel give
\[
 |g_0-g|\le 1/2,\qquad \|D^2g_0\|\le C m^6,\qquad
 D^2(q+g_0)\succeq0.
\]
For the last assertion, smoothing a quadratic changes only its constant
term. We must later approximate the factors of a positive matrix with
uniform control of the errors. This requires an upper bound on the
positive eigenvalues as well. Replace each eigenvalue of $D^2q$ above
$C'm^{12}$ by $C'm^{12}$, denote the resulting matrix by $Q$, and put
\[
 q_0(x)=\tfrac12 x^\top(Q+I)x,\qquad
 M(y)=D^2(q_0+g_0)(y)\quad(y\in K_{-h/4}).
\]
Then $0\preceq M\preceq C''m^{12}I$. Indeed the unchanged block of $M$
is at least $I$, the off-diagonal block has norm at most $Cm^6$, and
the Schur complement is bounded below by
$((C'-C^2)m^{12}+1-Cm^6)I$. Take $C'\ge C^2+C+1$.
This also covers either empty block by the corresponding diagonal bound.
At the end we shall add the SOS-convex quadratic
\begin{equation}\label{rel:restore}
 q-q_0+|x|^2/2 .
\end{equation}
The extra term $|x|^2/2$ has bounded height on $K$.

\subsection{Choosing the distribution of the averaging ellipsoid}
The smoothing will use points $ax+c t Tz$ for $z\in B$. A fixed matrix
$T$ makes it easy to preserve convexity, but its useful size and shape
change along the boundary. We keep $T$ fixed when differentiating the
smoothing and let its probability density depend on $x$. We need the
derivatives of that density to be small in the directions measured by
the polar barrier.

On the collar $\mathcal C=K+(h/10)B$ put
\[
 b_u(x)=s_u(x)+h,\qquad
 \Lambda_x(v)=\sup_{|u|=1}\frac{|u\cdot v|}{b_u(x)},\qquad
 \Xi_x(v)=\sup_{|u|=1}\frac{|u\cdot v|}{\sqrt{b_u(x)}} .
\]
The second norm is twice the infinitesimal norm of the square-root
metric of Dubiner \cite{Dub} on $K+hB$, in the form of Dai and Prymak
\cite[(1.3)]{DP}. Indeed the derivative of $\sqrt{b_u}$ in direction $v$
is $-u\cdot v/(2\sqrt{b_u})$, uniformly in $u$ here.
Throughout $\mathcal C$ we have $9h/10\le b_u\le 2d+2$ and
$|v|\lesssim\Xi_x(v)\lesssim\Lambda_x(v)\lesssim m\Xi_x(v)$.
All slacks $b_u$ and both norms remain comparable with their values at
$x$ when $\Lambda_x(y-x)\le1/2$. For the polar function
$U_h(x)=\log\operatorname{vol}((K+hB-x)^\circ)$,
Lemma~\ref{lem:polar} gives
\begin{equation}\label{rel:polar}
 |U_h|\lesssim L,\qquad D_v^2 U_h\gtrsim\Lambda_x(v)^2,\qquad
 |D_{v_1}\cdots D_{v_j}U_h|\lesssim_j\prod_{\nu=1}^j\Lambda_x(v_\nu)
 \quad(j\ge1).
\end{equation}
For the directional form of the last estimate, differentiate the
logarithm of $d^{-1}\int_{\mathbb S^{d-1}}b_u(x)^{-d}\,du$. Each
derivative of the integral costs at most a constant times the
corresponding factor $\Lambda_x(v_\nu)$ relative to the integral.

There is a smooth lower triangular matrix $A(x)$ with positive diagonal
such that
\begin{equation}\label{rel:chol}
 |A^{-1}v|\asymp\Xi_x(v),\qquad
 \|A^{-1}D_{v_1}\cdots D_{v_j}A\|
 \lesssim_j\prod_{\nu=1}^j\Lambda_x(v_\nu)\quad(j\ge1).
\end{equation}
To see this, take a maximal disjoint family of balls
$\Lambda_z(x-z)<c_0$ centered on $\mathcal C$. For small $c_0$ the
threefold dilates cover. Indeed intersecting balls have comparable
slacks at their centers with ratio at most $(1+c_0)/(1-c_0)$.
Any prescribed fixed dilates have bounded overlap if $c_0$ is
sufficiently small. The original disjoint balls corresponding to a
common point of the dilates are contained in a larger ball in one of
these norms and have comparable volumes. Each contains a Euclidean ball
of radius comparable to $h$, so their number is polynomial in $m$.
Use nonnegative smooth bumps in coordinates of inscribed John ellipsoids, equal
to one on the covering dilates and supported on slightly larger fixed
dilates. Normalizing by the sum gives a smooth partition $\eta_i$ on a
neighborhood of $\mathcal C$, with derivatives bounded by the right
side of \eqref{rel:chol}. This follows from the chain rule, comparability
of the norms and bounded overlap.

At each center $z_i$ take $M_i$ positive definite with $M_i^{1/2}B$
a John ellipsoid of the unit ball of $\Xi_{z_i}$. Form the Cholesky
factorization $AA^\top=\sum_i\eta_i M_i$. The contributing matrices are
comparable in the order of quadratic forms, which proves the norm
comparison. Differentiate the identity and multiply on the left and
right by $A^{-1}$ and $A^{-\top}$. At order $j$ the two highest terms
give $Z+Z^\top$ with $Z=A^{-1}D_{v_1}\cdots D_{v_j}A$ lower triangular.
The other terms satisfy the bound by induction, and the partition bound
controls the differentiated sum. Reading off $Z$ proves
\eqref{rel:chol}.

\begin{lemma}\label{rel:density}
On $\mathcal C$ there is a smooth family of probability densities
$w_x(T)=\rho(x,T)^2$ in the lower triangular entries of $T$, supported
on matrices of positive diagonal satisfying
\begin{equation}\label{rel:sizes}
 |u^\top T|\lesssim\sqrt{b_u(x)}\quad(|u|=1),\qquad
 |T^{-1}v|\lesssim m^\gamma\Xi_x(v).
\end{equation}
The root $\rho$ is smooth. For $j\ge1$ and
$\partial=D_{v_1}\cdots D_{v_j}$, with $T$ fixed,
\begin{equation}\label{rel:densitycost}
 \|\partial\rho\|_{L^2(dT)}+\|\partial w_x\|_{L^1(dT)}
 \lesssim_j L^{-1}\prod_{\nu=1}^j\Lambda_x(v_\nu).
\end{equation}
The analogous pointwise bounds hold with $L^{-1}$ replaced by $m^{C_0}$
for a constant $C_0$ independent of $j$, also for $j=0$.
\end{lemma}

\begin{proof}
Write $T=A(x)E C$ with $E_{ii}=e^{l_i}$ diagonal and $C$ unit lower
triangular. Choose the $l_i$ independently on disjoint intervals in
$[-\gamma L,0]$, ordered increasingly, with lengths and gaps at least
$c_d\gamma L$. Use rescaled smooth compactly supported square roots
of probability densities on the interiors of these intervals. Choose
the strict lower entries of $C$ independently of $l$, with a smooth
compactly supported square root of a probability density near the
identity. In dimension one use $C=1$. Write $\nu(l,C)$ for the product
of the roots. The Jacobian of $(l,C)\mapsto T$ is
\[
 J(T)=\prod_{i=1}^d(A_{ii}e^{l_i})^i=\prod_{i=1}^d T_{ii}^i.
\]
In fact row $i$ depends on earlier rows of the parameters and on
$l_i$ and the $i-1$ free entries of its own row, with determinant in
these last $i$ variables of absolute value $(A_{ii}e^{l_i})^i$.
Thus $\rho=J(T)^{-1/2}\nu(l,C)$, with the parameters recovered from
$x,T$. Formula \eqref{rel:chol} gives \eqref{rel:sizes}, since
$|u^\top A|\lesssim\sqrt{b_u(x)}$ by duality. We have
$\|A\|\lesssim1$ and $\|A^{-1}\|\lesssim m$, so the entries of $T$ are
bounded and $T_{ii}\gtrsim m^{-1-\gamma}$. These estimates hold also on
slightly enlarged parameter supports within the prescribed intervals.

At fixed $T$ the Jacobian factor is constant. Put $Z=A^{-1}D_v A$.
Differentiating $T=AEC$ gives
\[
 D_v l_i=-Z_{ii},\qquad
 D_v C=-E^{-1}(Z-\operatorname{diag}Z)E C .
\]
Every strict lower entry in the conjugated matrix contains a factor
$e^{l_k-l_i}\le m^{-c_d\gamma}$ with $k<i$. This is the reason for
ordering the intervals. Derivatives of $Z$ are bounded by the product
of the $\Lambda_x$ norms, including that of $v$, by
\eqref{rel:chol} and differentiation of $A^{-1}$. Inductively the same
product bound holds for every positive-order derivative of $l$, and
for every positive-order derivative of $C$ with the additional factor
$m^{-c_d\gamma}$. Indeed differentiating a ratio of diagonal entries
retains the ratio itself.

In each differentiated term of $\nu(l,C)$ we therefore either
differentiate $\nu$ in some $l_i$, at cost $O_j(L^{-1})$ in
$L^2(dl\,dC)$ by rescaling, or gain $m^{-c_d\gamma}$ from a derivative
of $C$. The change of variables cancels $J^{-1}$ in the squared norm.
This proves the first bound in \eqref{rel:densitycost}, and the second
follows by the product rule and Cauchy--Schwarz. The pointwise bounds
follow in the same way using the polynomial upper bound for $J^{-1}$.
All functions are extended by zero outside their parameter supports.
\end{proof}

\subsection{The variance and its three positive terms}
Let $\psi$ be smooth, even, supported in the open unit ball, with
$\int\psi^2=1$. Fix a small $c>0$ and put
\[
 R_T=ctT,\qquad
 h_T(x)=a^{-2}\int g_0(ax+R_Tz)\psi(z)^2\,dz,\qquad
 F_T=q_0+h_T .
\]
For $x\in\mathcal C$ and $T$ in the enlarged supports all sampled
points belong to $K_{-h/3}$. Indeed
\[
 s_u(ax)=a s_u(x)+h h_K(u)\ge a b_u(x),\qquad
 |u^\top R_T z|\lesssim c t\sqrt{b_u(x)}\lesssim c b_u(x)
\]
for $|z|\le1$. Take $c$ sufficiently small. We may extend $g_0$ by zero
outside $K_{-h/4}$ in the convolution. The bounded extension suffices
for smoothness of the convolution at fixed invertible $T$. On the
enlarged parameter supports the sampling kernel stays at least $h/12$
inside $K_{-h/4}$, so differentiation gives
\begin{equation}\label{rel:fixed}
 D^2F_T(x)=\int M(ax+R_Tz)\psi(z)^2\,dz\succeq0 .
\end{equation}
The factor $a^{-2}$ makes the Hessian of the quadratic in this formula
exact. By evenness, the modulus of $g$, and $|g-g_0|\le1/2$,
\[
 |h_T(x)-a^{-2}g(ax)|\lesssim1 .
\]

Write $\overline{H_T}=\int w_x(T)H_T(x)\,dT$ and define
\[
 b_T=h_T-\overline{h_T},\qquad
 p_T=\nabla h_T-\overline{\nabla h_T},\qquad
 \kappa=c_1/L,\qquad \beta_T=1+2\kappa b_T ,
\]
where $\nabla h_T$ is taken at fixed $T$. On the enlarged parameter supports $|b_T|\lesssim1$, so
we can fix $c_1>0$ small enough that $\beta_T\ge1/2$ on the enlarged
supports. Consider the smooth function
\begin{equation}\label{rel:W}
 W=\overline{F_T}
   +\kappa\bigl(\overline{F_T^2}-\overline{F_T}^{\,2}\bigr)
   +C_*U_h/L+|x|^2/2 .
\end{equation}
By \eqref{rel:res}, $a^{-2}-1=O(h)$, the bound for $b_T$ and
\eqref{rel:polar}, we have for each fixed $C_*$
\begin{equation}\label{rel:value}
 \|W-q_0-g\|_K\lesssim1 .
\end{equation}

We record smoothness estimates before computing the Hessian. Put
$G_x(v)=m^{1+\gamma}\Xi_x(v)$. For
$\partial=D_{v_1}\cdots D_{v_j}$ we have on the relevant supports
\begin{equation}\label{rel:center}
 |\partial h_T|\lesssim_j m^2\prod_\nu G_x(v_\nu),\qquad
 |\partial b_T|\lesssim_j \prod_\nu G_x(v_\nu)
 \qquad(j\ge0).
\end{equation}
For the first estimate change variables to $y=ax+R_Tz$ and
differentiate the kernel at fixed $y,T$. Each derivative costs at most
$C_j |R_T^{-1}v_\nu|\lesssim_j G_x(v_\nu)$ in the integral norm.
For the second estimate fit $g$ by one affine function on
$K\cap(ax+C_dtB)$ with error $O(1)$ by the affine approximation fact
and subdivision. Take the ball large enough for all samples including
the first mollification, with room to spare. Subtract this affine
function with its coefficients held fixed. Both even smoothings preserve
the same affine contribution to $h_T$ for every $T$, namely $a^{-2}$
times its value at $ax$. It cancels identically in $b_T$ in a
neighborhood of the point. Write $h_T^0$ for the resulting residual.
In the derivative of its mean the term indexed by
$I\subseteq\{1,\ldots,j\}$ is
\[
 \int (\partial_I w_x)(\partial_{I^c} h_T^0)\,dT ,
 \qquad \partial_I=\prod_{\nu\in I}D_{v_\nu}.
\]
For $I=\varnothing$ use the unit mass. Otherwise \eqref{rel:densitycost}
bounds the first factor in $L^1(dT)$ by
$C_jL^{-1}\prod_{\nu\in I}\Lambda_x(v_\nu)$.
The first kernel argument bounds the second uniformly on the support
by $C_j\prod_{\nu\notin I}G_x(v_\nu)$, since the residual is bounded.
As $\Lambda_x\lesssim G_x$, summation proves the second estimate.
In particular $\sqrt{\beta_T}$ satisfies the
second estimate of \eqref{rel:center}, using a smooth extension of the
square root below $1/2$ when needed. For $p_T$ and $W$ the same
derivative estimate holds with a prefactor $m^{C_0}$ independent of
$j$. This follows from \eqref{rel:polar}, \eqref{rel:densitycost},
\eqref{rel:center} and the polynomial bound for $q_0$.
Any fixed number of extra coordinate derivatives can likewise be
absorbed into such a prefactor since $G_x(v)\lesssim m^{2+\gamma}|v|$.

At a fixed $x$ and in direction $v$ write a prime for $D_v$ and
$w=w_x(T)$. To differentiate the mean and variance we may first
subtract from all $F_T$ the same affine function, chosen so that the
mean of their values and that of their fixed-parameter gradients vanish
at $x$. The variance is unchanged and the mean changes by an affine
function. The centered values and gradients at this point are $b_T,p_T$.
Two differentiations of the first two terms in \eqref{rel:W} give
\[
 \begin{aligned}
 &\int w\beta_T D_v^2 F_T\,dT
 +2\kappa\int w(p_T\cdot v)^2\,dT
 +2\int w'\beta_T(p_T\cdot v)\,dT\\
 &\hspace{12mm}+\int w''(b_T+\kappa b_T^2)\,dT
 -2\kappa\left(\int w'b_T\,dT\right)^2 .
 \end{aligned}
\]
Thus the variance supplies a square with which to absorb the term in
$w'$. Using $w'=2\rho\rho'$ gives
\begin{equation}\label{rel:three}
 \begin{aligned}
 D_v^2W
 &=\int w\beta_T D_v^2 F_T\,dT
   +\int\left(\sqrt{2\kappa}\,\rho\, p_T\cdot v
         +\sqrt{2/\kappa}\,\beta_T\rho'\right)^2\,dT\\
 &\quad+v^\top H(x)v ,
 \end{aligned}
\end{equation}
where
\begin{equation}\label{rel:H}
 \begin{aligned}
 v^\top H(x)v
 &= |v|^2+C_*D_v^2 U_h/L
    -\frac{2}{\kappa}\int\beta_T^2(\rho')^2\,dT\\
 &\quad +\int w''(b_T+\kappa b_T^2)\,dT
      -2\kappa\left(\int w'b_T\,dT\right)^2 .
 \end{aligned}
\end{equation}
By \eqref{rel:densitycost} the last three terms of \eqref{rel:H}
together have absolute value at most $C\Lambda_x(v)^2/L$.
In particular, the first of those terms costs $O(1/(\kappa L^2))$
times $\Lambda_x(v)^2$. Now choose $C_*$ large enough in
\eqref{rel:polar} to obtain
\begin{equation}\label{rel:positive}
 v^\top H(x)v\asymp |v|^2+\Lambda_x(v)^2/L .
\end{equation}
The rest of the proof turns the three terms of \eqref{rel:three} into
polynomial squares with an error to which Lemma~\ref{lem:repair}
applies.

\subsection{Polynomial approximation on small patches}
Here the regions where we can average have thickness of order $m^{-2}$
in some directions. We give the comparison between their polynomial
approximations explicitly. Use the mass convention of
Section~\ref{sec:transfer}, with
\[
 N=\lceil m^{1+2\gamma}\rceil
\]
in place of $m$ in the degree bound. The relation $\equiv$ still
requires mass $O_A(m^{-A})$ for every $A>0$.

Cover $\mathcal C_0=K+(h/32)B$ using balls
$\Xi_{z_i}(x-z_i)<c_2t$ centered on $\mathcal C_0$ and fixed dilates
as in the proof of \eqref{rel:chol}. Indeed,
$\Lambda_z(x-z)\lesssim m\Xi_z(x-z)$, so all slacks remain comparable
on the required dilates for sufficiently small $c_2$. Each original
ball contains a Euclidean ball of radius $\gtrsim h$. All fixed
enlargements used below lie in $\mathcal C$, since
\[
 |b_u(x)-b_u(z_i)|\le C c_2 t\sqrt{b_u(z_i)}
 \le C' c_2 b_u(z_i),\qquad b_u(z_i)\ge31h/32 .
\]
Choose all dilation factors first and $c_2$ sufficiently small last.
Take smooth cutoffs $p_i$ on the enlarged balls such that
\[
 \sum_i p_i^2=1\quad\text{near }\mathcal C_0,\qquad
 |D_{v_1}\cdots D_{v_j}p_i|
 \lesssim_j \prod_{\nu=1}^j m\Xi_{z_i}(v_\nu).
\]
For example, start with bumps equal to one on the covering dilates and
multiply each by a smooth function of the sum of their squares agreeing
with the reciprocal square root above $1/2$. The definition is smooth
also where all the bumps vanish. There are polynomially many patches
and bounded overlap.

For the chart at $z_i$ choose $d$ unit normals $u_k$ maximizing the
absolute determinant of the rows $u_k^\top/\sqrt{b_{u_k}(z_i)}$.
Row replacement gives
\begin{equation}\label{rel:rows}
 \Xi_{z_i}(v)\le\sum_{k=1}^d
        |u_k\cdot v|/\sqrt{b_{u_k}(z_i)} .
\end{equation}
Let $R>8d$ be fixed. Define the affine chart $x=X_i(\xi)$ by
\[
 b_{u_k}(x)=R(1-\xi_k)/2,\qquad \xi_k=\cos\theta_k .
\]
The full box $X_i([-1,1]^d)$ contains $\mathcal C$ in its interior.
The coordinates $\xi_k$ are affine functions of $x$ bounded by one
on $K$, with bounded gradients. The inverse of the matrix of unscaled
rows $u_k^\top$ has norm $O(m)$ by \eqref{rel:rows} and
$|v|\lesssim\Xi_{z_i}(v)$, so points of the full box have norm $O(m)$.

Call $a_i$ a local function if it is smooth, supported on the patch or
a specified fixed enlargement, and satisfies, for some $C_0$
independent of $j$,
\begin{equation}\label{rel:local}
 |D_{v_1}\cdots D_{v_j}a_i|
  \le C_j m^{C_0} L^{C_j}\prod_{\nu=1}^j G_{z_i}(v_\nu)
 \qquad (j\ge0).
\end{equation}
At points of the enlargement we have
\[
 \Xi_{z_i}(\partial_{\theta_k}x)\lesssim1,\qquad
 \Xi_{z_i}(\partial_{\theta_k}^{\,r}x)\lesssim_r m\quad(r\ge2)
\]
by \eqref{rel:rows} and $|\sin\theta_k|\lesssim\sqrt{b_{u_k}(z_i)}$.
Mixed derivatives of $X_i(\cos\theta)$ in distinct angles vanish.
The chain rule bounds angular derivatives of order $j$ by
$C_jm^{C_0+(1+\gamma)j}L^{C_j}$, since
$m^{1+\gamma}m\le m^{r(1+\gamma)}$ for $r\ge2$.

Write $[a_i]_i$ for the Fourier truncation in these angles through
frequency $N$ in each variable. Evenness makes this a polynomial of
degree at most $dN$ in $x$. The errors decrease rapidly on the whole
box, with all fixed derivatives. Indeed, integration by parts $j$ times
in a largest frequency $k>N$ bounds the coefficient by
\[
 C_jm^{C_0}L^{C_j}(m^{1+\gamma}/k)^j .
\]
Summing even with a fixed power of $k$ gives rapid decay on taking $j$
large. Each differentiation in an algebraic coordinate costs at most
a constant times $k^2$ by Markov's inequality. Thus fixed physical
derivatives commute with brackets modulo $\equiv$. This uses
Chebyshev orthogonality on the entire box, which bounds the coefficient
sum of a polynomial of degree $O(N)$ by a polynomial in $m$ times its
supremum norm there. The same reasoning holds on a fixed number of
independent boxes with the indicated angular bounds. All brackets are
controlled, and products in one chart agree with the bracket of the
product modulo $\equiv$.

\subsection{Comparison on two boxes}
\begin{lemma}\label{rel:overlap}
For local functions $a_i,a_j$ in two charts we have
\begin{equation}\label{rel:product}
 [a_i]_i[a_j]_j\equiv[a_i a_j]_i .
\end{equation}
Also, if a local function $a_i$ vanishes on $\mathcal C_0$, then
$[a_i]_i\equiv0$.
\end{lemma}

\begin{proof}
The device in both assertions is to keep two box variables independent.
If a difference of smooth functions on the product of the boxes is
a sum of affine differences times smooth coefficients with the angular
bounds above, truncate each coefficient there. The affine factors have
at most polynomial size there. The resulting polynomial identity has
rapidly decreasing error in Chebyshev mass by orthogonality. We can
then identify the physical variables, making the affine differences
vanish. Each Chebyshev coordinate in the error is still admissible on
$K$.

Write $x=X_i(\cos\theta)$ and $y=X_j(\cos\varphi)$. Call the centers
near if for every unit $u$,
\begin{equation}\label{rel:near}
 |b_u(z_i)-b_u(z_j)|\le
 C_1c_2t\bigl(\sqrt{b_u(z_i)}+\sqrt{b_u(z_j)}\bigr),
\end{equation}
where $C_1$ exceeds twice the support dilation factors. If this fails
for some $u$, the supports are disjoint and on their product
\[
 |u\cdot(x-y)|\gtrsim
 t\bigl(\sqrt{b_u(z_i)}+\sqrt{b_u(z_j)}\bigr).
\]
Divide $a_i(x)a_j(y)$ by $u\cdot(x-y)$, extending the quotient by zero
off the product of the supports. On the patches the first angular
derivatives of the denominator are bounded by a constant times the
sum of square roots, by the estimates after \eqref{rel:local}.
Derivatives of order at least two cost at most an extra factor $m$.
Dividing these bounds by the separation gives $O_r(m^r)$ at every
positive order $r$. Thus the quotient has the required angular bounds,
including a fixed polynomial prefactor for the reciprocal itself.
The two-box argument proves that the product is equivalent to zero.

For near centers divide \eqref{rel:near} by the sum of square roots.
Since $b_u\gtrsim h$, the slacks and both norms at the two centers are
comparable, and their distance in either $\Xi$ norm is $O(c_2t)$.
Thus $a_j$ is local also in a fixed enlargement of the first patch.
It suffices to show $[a_j]_i\equiv[a_j]_j$ and use the product rule in
one chart.

Choose an invertible matrix $S$ with $|Sv|\asymp\Xi_{z_i}(v)$ and
put $r=|S(x-y)|$. Use a smooth cutoff in $r^2/(c_2t)^2$, equal to
one for $r\le c_2t$ and zero for $r\ge2c_2t$. On this part write
\[
 a_j(x)-a_j(y)
 =\int_0^1 \nabla a_j(y+s(x-y))\cdot(x-y)\,ds .
\]
Where the integrand or its derivatives matter, the segment meets the
support and both endpoints lie in fixed enlargements of both patches.
Hence the derivative bounds hold uniformly in $s$, by
\eqref{rel:local} and the angular estimates for $x,y$. The cutoff
costs at most $O_k(m^k)$ in derivatives of order $k$, since the
first derivatives of $Sx,Sy$ are bounded here, the higher ones are
$O_k(m)$, and the cutoff has scale $c_2t$ in $S(x-y)$.

On the complementary part use
\[
 a_j(x)-a_j(y)
 = S(x-y)\cdot
   \frac{S(x-y)}{r^2}\bigl(a_j(x)-a_j(y)\bigr).
\]
After multiplication by the complementary cutoff the coefficient
extends smoothly across the diagonal. To check its derivatives suppose
$x$ meets the support and $r\ge c_2t$. For each selected normal of the
second chart,
\[
 b_u(y)\le C\bigl(b_u(z_j)+r\sqrt{b_u(z_j)}\bigr)
\]
by $|u\cdot(x-y)|\lesssim r\sqrt{b_u(z_j)}$.
Consequently \eqref{rel:rows} bounds the first angular derivatives
of $Sy$ by $C\sqrt{1+r/t}$. Higher derivatives are $O_k(m)$ on the
entire box. Dividing the first bound by $r$ costs $O(m)$, and the
higher bounds divided by $r$ cost $O_k(m^2)\le O_k(m^k)$ for $k\ge2$.
The same estimates hold for $Sx$, and the argument interchanges $x,y$
if $y$ meets the support. The derivatives of $z/|z|^2$ of order $k$
are $O_k(|z|^{-1-k})$. Indeed a term of total angular order $j$
in this composition is bounded by
\[
 C_j r^{-1}\prod_{\nu=1}^k
  \frac{|\partial^{\alpha_\nu}(S(x-y))|}{r}
 \lesssim_j r^{-1}m^j,\qquad
 |\alpha_\nu|\ge1,\quad\sum_\nu|\alpha_\nu|=j .
\]
On the transition region the cutoff obeys the same estimate without
$r^{-1}$, since $r\asymp t$ there. This proves the angular bounds for the
coefficient on the complementary part. We can therefore truncate in
both boxes as described above, proving the change of chart and
\eqref{rel:product}.

Finally suppose $a_i=0$ on $\mathcal C_0$ and choose any point at
which $a_i\ne0$, if one exists. Separation gives a unit $u$ with
$s_u<-h/32$ there. At that point $b_u<h$, so $b_u(z_i)\lesssim h$.
The oscillation of $s_u$ throughout the patch is at most
$C c_2t\sqrt{b_u(z_i)}$. Decrease $c_2$ so that $s_u\le-h/64$
throughout. Use an independent variable $z=R(1-\cos\tau)/2$ on
$[0,R]$ and divide $a_i(x)$ by $z-s_u(x)$ on its support. The
denominator is $\gtrsim z+h$, its first angular derivatives are
$O(\sqrt z+\sqrt h)$ and its higher ones $O_k(1)$. The relative
derivative costs are again $O_k(m^k)$. Truncate on this product box
and substitute $z=s_u(x)$, which is admissible on $K$. This proves
the second assertion.
\end{proof}

\subsection{A polynomial partition and the Hessian}
The next step prevents errors from derivatives of the cutoffs. Set
$S_0=\sum_i[p_i^2]_i$. By Lemma~\ref{rel:overlap},
\[
 S_0^2-S_0\equiv
 \sum_i\left[p_i^2\left(\sum_jp_j^2-1\right)\right]_i\equiv0 .
\]
Each function in the last sum is local by bounded overlap and
comparability on intersecting patches, and vanishes on $\mathcal C_0$.
Differentiating gives $(2S_0-1)\partial_k S_0\equiv0$.
Since $(2S_0-1)^2\equiv1$, another multiplication yields
$\partial_k S_0\equiv0$. We have $S_0(0)=1$ up to a rapidly decreasing
error. Integrating along $sx$ for $0\le s\le1$ proves
\begin{equation}\label{rel:unity}
 \sum_i[p_i^2]_i\equiv1 .
\end{equation}
Indeed the affine forms in a representation of each derivative stay
admissible under $x\mapsto sx$, and multiplication by $x_k$ is
controlled.

Take the polynomial
\[
 P_0=\sum_i [p_i^2 W]_i .
\]
Each localized function satisfies \eqref{rel:local} by
\eqref{rel:center} and the estimates following it. Thus on $K$ the
error $P_0-W$ decreases rapidly. We claim
\begin{equation}\label{rel:cancel}
 D^2P_0\equiv\sum_i [p_i^2 D^2W]_i .
\end{equation}
Indeed, commute differentiation with brackets and expand. For each
extra term, with $a_i$ a fixed positive-order derivative of $p_i^2$
and $V$ a derivative of $W$ of order zero or one, we have
\[
 [a_iV]_i\equiv[a_i]_i\sum_j[p_j^2V]_j .
\]
By \eqref{rel:product} the difference is equivalent to the bracket of
$a_i V(1-\sum_j p_j^2)$, which vanishes on $\mathcal C_0$.
Now sum over $i$ and differentiate \eqref{rel:unity} to obtain
\eqref{rel:cancel}.

\subsection{Polynomial squares and completion of the proof}
For each term of \eqref{rel:three} we exhibit local factors to which
we can apply the brackets before squaring. In the first term of that
identity change variables in \eqref{rel:fixed} to $y=ax+R_Tz$. After
multiplication by $p_i^2$ the result is
\[
 \int\!\!\int_{K_{-h/4}} A_i(x,T,y)^2\,v^\top M(y)v\,dy\,dT ,
\]
where
\[
 A_i(x,T,y)=p_i(x)\rho(x,T)\sqrt{\beta_T(x)}
      (\det R_T)^{-1/2}\psi(R_T^{-1}(y-ax)).
\]
Here $M(y)$ is positive semidefinite and independent of $x$. The
factors $A_i$ satisfy \eqref{rel:local} uniformly in $T,y$.
In fact $\det R_T$ has a polynomial lower bound on the supports, and
$|R_T^{-1}v|\lesssim G_x(v)$. Apply Lemma~\ref{rel:density} and
\eqref{rel:center} to the other factors. By the same estimates the
coefficients of $v$ in
\[
 p_i\bigl(\sqrt{2\kappa}\,\rho\, p_T\cdot v+
                 \sqrt{2/\kappa}\,\beta_T D_v\rho\bigr)
\]
are local functions for the second term. Both constructions can use
one bounded integration box of lower triangular matrices with
$T_{ii}\ge c' m^{-1-\gamma}$. Set the factors to zero for irrelevant parameters and outside the
enlarged patches, whose edges are disjoint from the supports of $p_i$. The enlargements in the sampling estimates ensure
smoothness across the edges of the supports.

For the last term take a constant invertible matrix $B_i$ with
$|B_iv|\asymp\Lambda_{z_i}(v)$ and write
$J_i=B_i^{-\top}H B_i^{-1}$. By \eqref{rel:positive} its eigenvalues
on the enlarged patch lie in $[c'/L,C']$. For $j\ge1$ we have
\begin{equation}\label{rel:root}
 \|D_{v_1}\cdots D_{v_j}J_i\|
 \lesssim_j L\prod_{\nu=1}^j G_{z_i}(v_\nu).
\end{equation}
To check this, test \eqref{rel:H} with $v=B_i^{-1}e$ for a unit $e$.
Then $\Lambda_x(v)\lesssim1$. In the differentiated integrals bound
the two factors from $\rho'$ in $L^2(dT)$ and the derivatives of $w$
in $L^1(dT)$ by \eqref{rel:densitycost}. Use
\eqref{rel:center} for $b_T$ without any power of $m$ in front,
and \eqref{rel:polar} for the polar term. The only possible loss in
the coefficients is $O(1/\kappa)=O(L)$. This proves \eqref{rel:root}.

The positive square root $Y_i=J_i^{1/2}$ is smooth. Indeed the
linearization $X\mapsto Y_i X+XY_i$ is invertible, with inverse norm
$O_d(\sqrt L)$ by diagonalization. Differentiating $Y_i^2=J_i$ and
using this inverse inductively gives \eqref{rel:root} for $Y_i$ with
$L$ replaced by $L^{C_j}$. Since $\|B_i\|\lesssim m^2$, the entries of
$p_iY_i B_i$ satisfy \eqref{rel:local}. Their squared action on $v$
equals $p_i^2v^\top Hv$.

Replace each of these local factors by its bracket and then square.
The resulting forms are sums of polynomial squares in $(x,v)$,
including after integration. For the first term one may factor the
$x$-independent matrix $M(y)$ or integrate the positive Gram matrices directly.
The coefficients are integrable for fixed $m$ by the uniform bounds
on the full boxes and bounded parameter domains. The bracket of each
localized term agrees modulo $\equiv$ with the corresponding form
obtained this way. Indeed the errors on the entire box decrease
rapidly, all factors and $M(y)$ have polynomial bounds, and orthogonality
converts the polynomial errors on the box to mass estimates.
The polynomial number of patches preserves these estimates.

By \eqref{rel:cancel}, $D^2P_0$ is therefore a polynomial matrix whose
quadratic form is a sum of squares, plus a symmetric error $E\equiv0$.
Lemma~\ref{lem:repair} gives a polynomial $V$ of degree $O(N)$ with
rapidly decreasing norm on $K$ such that $P_0+V$ is SOS-convex.
Add \eqref{rel:restore}. By \eqref{rel:value} and the approximation of
$W$ this incurs a total error $O(1)$ in the normalized problem.
The degree is $O(N)=O(m^{1+\sigma})$. Restoring the original modulus
and undoing the affine change of variables proves
Theorem~\ref{thm:relative}.

\section{Concluding remarks}

Can one remove the degree loss in Theorem~\ref{thm:relative}?
More precisely, for every convex body $K\subset\R^d$, continuous
convex $f$ on $K$ and $m\ge2$, does
\[
 \inf_{\substack{P\in\Pi_m\\ P\ \mathrm{SOS\text{-}convex}}}
   \|f-P\|_K
 \ \le\ C_d\inf_{q\in\Pi_2}\omega_2(f-q,D/m;K)
\]
hold? The quadratic on the right need not be
convex. An affirmative answer, combined with the quadratic fitting
argument in Section~\ref{sec:relative}, would give the exact degree
order $n^{3/2}$ for the uniform third-modulus estimate in dimensions
$d\ge2$.

On the rectangle $K=[0,1]\times[-1,1]$, is $L_K^K(n,n)=o(n)$?
For every $\eta>0$ and all sufficiently large $n$ we have
\[
 n^{2/3}\lesssim L_K^K(n,n)\le L_K^{\R^2}(n,n)
 \lesssim_\eta n^{1+\eta}.
\]
The lower bound is Proposition~\ref{prop:face}. For the upper bound
apply Theorem~\ref{thm:power} at scale $D/k$ with
$k=\lfloor c_\eta n^{2/(3+\eta)}\rfloor$ and $\varepsilon=\eta/2$.
Taking $c_\eta$ small gives degree at most $n$. Subdividing the third
difference costs at most $\lceil n/k\rceil^3$, by cubing the translation
identity of Section~\ref{sec:geometry}. The linear lower bound for global
convexity uses a chord just beyond the face. On moving the chord inside,
the negative midpoint difference disappears. A positive answer would
separate the two requirements at the original degree.

Finally, can one choose a single polynomial in Theorem~\ref{thm:integral}
with constant $C_d$ for all $p$ on arbitrary convex bodies?
The factor $p$ enters through the one-dimensional maximal inequality
in Section~\ref{sec:integral}. Theorem~\ref{thm:main} gives the desired
estimate at infinity for a separately chosen polynomial. Interpolating
between two choices does not give a simultaneous estimate.

\section*{AI statement}
OpenAI's GPT-6.3 Astra, Anthropic's Claude Fable 5.2 and Google's
Gemini Carbon assisted with proof development and verification.
The author takes full responsibility for all mathematical results
and the contents of this manuscript.

\appendix

\section{A single counterexample for all \texorpdfstring{$p>1$}{p greater than one}}\label{sec:fixed}

In Section~\ref{sec:strip} the function varied with the degree.
We now place strips of many widths in a single function. At a given
width we use many parallel strips, so that the lower bound survives
integration in the transverse variable.

\begin{theorem}\label{thm:fixed}
Let $K=[-1,1]^d$, $d\ge2$, and $D=2\sqrt d$. Let
$\rho\colon[0,1]\to[0,\infty)$ be continuous, nondecreasing and
concave, with $\rho(0)=0$ and $\rho(h)/h\to\infty$ as $h\downarrow0$.
There are a convex $f\in C^2(K)$ and integers $n_j\to\infty$ such that
\[
 \|D^2f(u)-D^2f(v)\|_{\mathrm{op}}\le C_d\rho(|u-v|)
 \qquad (u,v\in K,\ |u-v|\le1)
\]
and, for every $1<p\le\infty$,
\[
 \lim_{j\to\infty}
 \frac{\displaystyle\inf_{\substack{P\in\Pi_{n_j}\\ P_{yy}\ge0\ \mathrm{on}\ K}}
              \|f-P\|_{L^p(K)}}
      {\omega_{3,p}(f,D/n_j;K)}=\infty .
\]
Here $y$ is the second coordinate. Both $f$ and the sequence of
degrees are independent of $p$.
\end{theorem}

For instance, $\rho(h)=h\log(e/h)$ gives one example in
$C^{2,\alpha}(K)$ for every $0<\alpha<1$.

\begin{proof}
Write $x,y$ for the first two coordinates. We first construct one
smooth summand, centered at $x=b$. Put $X=x-b$, $z=X-ty$ and take
\[
 0<c<t<r<1,\qquad r\le c^2/t^2 .
\]
Use the quartic part of \eqref{eq:stripdata} with its vertical
quadratic term,
\[
 B(X,y)=\tfrac12 X^2y^2-\tfrac t3 Xy^3+\tfrac{t^2}{12}y^4
               -\tfrac{c^2}4 y^2,\qquad
 W_0(z)=-\frac{(3c^2-z^2)_+^2}{12t^2}.
\]
Convolve $W_0$ with an even smooth probability density supported on
$[-c/4,c/4]$, obtained by dilating a fixed density. The result $W$
is supported on $[-2c,2c]$ and
$\|W^{(k)}\|_\infty\lesssim_k c^{4-k}/t^2$ by scaling.
Since $W_0$ is $C^1$, its weak second derivative satisfies
\[
 t^2W_0''(z)=(c^2-z^2)\mathbf 1_{\{|z|<\sqrt3c\}}\ge c^2-z^2 .
\]
Convolution lowers the last quadratic by at most $c^2/16$.
Thus $V(X,y)=B(X,y)+W(z)$ has $V_{yy}\ge7c^2/16$ since
$B_{yy}=z^2-c^2/2$. Outside $|z|\le2c$ we have $V_{yy}=B_{yy}$,
so $V_{yy}\gtrsim z^2+c^2$ everywhere.

Choose $\chi$ to be the square of a smooth bump supported in $(-1,1)$,
with $0\le\chi\le1$ and $\chi=1$ on $[-1/2,1/2]$. Then
$|\chi'|\lesssim\sqrt\chi$. Set $H(X,y)=r\chi(X/r)V(X,y)$.
For $|y|\le2$ and $a+k\le2$, the formulas above give
$|\partial_X^a\partial_y^k V|\lesssim(|X|+t)^{2-a}$.
Each $y$ derivative on the correction brings a factor $t$.
On the support of the cutoff, $|X|+t\le2r$. The product rule gives
\begin{equation}\label{fix:bounds}
 \|H\|_{C^2}\lesssim r,\qquad
 \|r\chi(X/r)B\|_{C^3}\lesssim1,\qquad
 \|H\|_{C^3}\lesssim r/t .
\end{equation}
Indeed, third derivatives involving the cutoff cost $O(1)$, those
of $B$ are bounded there, and those of $W(z)$ cost $O(c/t^2)$
before multiplication by $r$. Moreover
\[
 |H_{Xy}|\lesssim r\sqrt{\chi(X/r)}(|X|+t),\qquad
 H_{yy}\gtrsim r\chi(X/r)(z^2+c^2).
\]
Since $r(|X|+t)^2\lesssim r(z^2+t^2)\le z^2+c^2$, we obtain
$|H_{Xy}|^2\lesssim H_{yy}$. Consequently a single fixed
quadratic $C_0x^2/2$ makes $C_0x^2/2+H(x-b,y)$ convex for every
choice of these parameters, by the two-by-two determinant test.

\smallskip
\noindent\emph{Placing the strips.}
For $j\ge4$ let $\lambda_j=2^{-j-5}$, $\ell_j=j!$ and
$M_j=\exp(\ell_j)$. Starting with $t_3=1$, choose $t_j=1/n_j$
recursively, with $n_j$ an integer so large that
\begin{equation}\label{fix:scales}
 r_j=t_jM_j\le
 \min\{\rho(t_j),\lambda_j^{20},\ell_j^{-2},t_{j-1}^4\}.
\end{equation}
This is possible by the hypothesis on $\rho$. Set $c_j=t_j/\ell_j$,
so $r_j\le c_j^2/t_j^2$. In the concentric half of the interval
$J_j$ of radius $\lambda_j$ about $2^{-j}$, take a maximal row of
points $b_{ji}$ spaced $4r_j$ apart. Their number satisfies
$N_j\asymp\lambda_j/r_j$. Write $H_j$ for $H$ at these parameters
and put
\[
 F_j(x,y)=\sum_{i=1}^{N_j} H_j(x-b_{ji},y),\qquad
 f(x,y)=C_0x^2/2+\sum_{j\ge4} F_j(x,y).
\]
All supports of the summands $H_j(x-b_{ji},y)$ are disjoint in $x$,
since the $J_j$ are disjoint and each contains its strips.
Thus \eqref{fix:bounds} gives $\|F_j\|_{C^2}\lesssim r_j$ and
$\|F_j\|_{C^3}\lesssim M_j$. The series converges in $C^2$ on a
neighborhood of $K$, using the same formula in the remaining
coordinates. At any point at most one strip contributes to the
Hessian, so the single quadratic proves convexity. For $h=|u-v|\le1$,
\[
 \|D^2F_j(u)-D^2F_j(v)\|_{\mathrm{op}}
 \lesssim\min(r_j,M_jh)\le\rho(h).
\]
Use concavity for $h\le t_j$ and monotonicity otherwise. At most two
levels contribute to the difference, proving the stated modulus.

\smallskip
\noindent\emph{The third differences.}
Fix $1<p\le\infty$ and put $\nu=1/p$, with $\nu=0$ at infinity.
For the current level abbreviate $n=n_j$, $t=t_j$, $r=r_j$,
$c=c_j$, $M=M_j$, $\ell=\ell_j$, $\lambda=\lambda_j$,
$N=N_j$ and $b_i=b_{ji}$. We claim that
\begin{equation}\label{fix:modulus}
 \omega_{3,p}(f,Dt;K)
 \lesssim_d t^3\left(1+\sum_{k<j,\ k\ge4}M_k+
                  \frac{\lambda^\nu M^{1-\nu}}{\ell^{4+\nu}}\right).
\end{equation}
The quadratic drops out. For earlier levels and the current cutoff
quartics, integrate the third directional derivative three times
along each admissible segment and use \eqref{fix:bounds}.
Later levels cost at most $C_d\sum_{k>j}r_k\lesssim_d t^4$ by
\eqref{fix:scales}. The current corrections have height
$O(rc^4/t^2)$ and total support of volume $O_d(Nc)$. Each fixed-step
difference costs at most eight times their $L^p$ norm by translation.
Substituting $N\asymp\lambda/r$ gives \eqref{fix:modulus}.
The modulus is positive for every positive step bound, since on an
open subset inside a strip, off the correction and where $\chi=1$,
the function is a polynomial of degree four in $y$.

\smallskip
\noindent\emph{Localizing the curvature test.}
We need to test a polynomial near each strip without shortening the
interval in Lemma~\ref{lem:bern}. For $|\xi|\le1/2$ use
\[
 D_n(s)=\frac{1-T_n(s)}{n^2(1-s)},\qquad
 U_\xi(x)=D_n(1-(x-\xi)^2/2)^6,\qquad L_\xi=2U_\xi-U_\xi^2 ,
\]
where $T_n$ is the Chebyshev polynomial and $D_n(1)=1$.
At $s=\cos\theta$, $D_n(s)$ is the square of
$\sin(n\theta/2)/(n\sin(\theta/2))$. Hence
$0\le D_n(s)\le\min(1,2/(n^2(1-s)))$ for $-1\le s<1$.
For $|x|\le1$ this gives
\[
 0\le L_\xi(x)\le1,\qquad L_\xi(x)\lesssim(1+n|x-\xi|)^{-12}.
\]
The degree is at most $24n$, and $1-L_\xi=(1-U_\xi)^2$ vanishes to
order at least four at $\xi$. Thus for any univariate $R$ of degree
at most $n$, Lemma~\ref{lem:bern} applied to $L_\xi R$ gives
\begin{equation}\label{fix:local}
 |R^{(k)}(\xi)|\lesssim n^{k+\nu}\|L_\xi R\|_{L^p[-1,1]}
 \qquad(k=0,1,2).
\end{equation}

Let $P\in\Pi_n$ satisfy $P_{yy}\ge0$ on $K$. For the $i$th strip put
\[
 Q_i=C_0x^2/2+r B(x-b_i,y),\qquad
 R_i=P-Q_i,\qquad \xi_i(y)=b_i+ty .
\]
Along $x=\xi_i(y)$ we have $(R_i)_{yy}\ge rc^2/2$.
At fixed remaining coordinates, test \eqref{eq:striptest} translated
by $b_i$ against a nonnegative $\varphi\in C_c^2(-1,1)$ of integral
one. Integration by parts gives
\[
 rc^2/2\le
 \int_{-1}^1\big(\varphi'' R_i+2t\varphi'(R_i)_x
                   +t^2\varphi(R_i)_{xx}\big)(\xi_i(y),y)\,dy .
\]
Only now apply \eqref{fix:local} in $x$ at $\xi_i(y)$, so no
derivative falls on the moving weight. Since $tn=1$, H\"older's
inequality in $y$ followed by integration in the remaining
coordinates gives
\begin{equation}\label{fix:test}
 \|L_{\xi_i(y)}(x) R_i\|_{L^p(K)}\gtrsim_d rc^2 t^\nu .
\end{equation}
At infinity use the supremum in each variable.

We can replace $R_i$ in \eqref{fix:test} by $P-f$. To see this,
estimate the weighted $f-Q_i$ on three regions.
On $|x-b_i|\le r/2$ only the correction remains. Its norm is at
most $C_d rc^{4+\nu}/t^2$, a fraction $O_d(\ell^{-2-\nu})$ of
$rc^2t^\nu$. In the rest of $J_j$ write $w=|x-\xi_i(y)|\ge r/4$.
Any active strip there is at the current level and has size $O(r^3)$,
while $r|B(x-b_i,y)|\lesssim r(|x-b_i|+t)^2$. Hence
$|f-Q_i|\lesssim rw^2$. The weighted norm on this region is at most
\[
 C_d r t^{2+\nu} M^{-10+\nu},
\]
by integrating $(rw^2(t/w)^{12})^p$ from $r/4$ to infinity, or
taking the supremum for $\nu=0$. Its ratio to $rc^2t^\nu$ is
$O_d(\ell^2M^{-10+\nu})$. Outside $J_j$ we have $w\ge\lambda/4$
and $|f-Q_i|\lesssim1$. The norm there is $O_d((t/\lambda)^{12})$,
which is $o(rc^2t^\nu)$ since $rc^2t^\nu=t^{3+\nu}M/\ell^2$
and $t\le\lambda^{20}$. All three bounds are uniform in $i$.

For fixed $y$ the centers $\xi_i(y)$ are $4r$ apart, with $nr=M$.
Thus $\sum_i L_{\xi_i(y)}(x)^p\lesssim1$ for finite $p$, by the
decay of the weights and $L_\xi\le1$. Sum the resulting lower
bounds for the weighted error in $p$th powers, using just one strip
at infinity. We obtain
\[
 \|P-f\|_{L^p(K)}\gtrsim_d N^\nu rc^2 t^\nu
 \asymp t^3\frac{\lambda^\nu M^{1-\nu}}{\ell^2}.
\]
For fixed $\nu<1$, the sum of the earlier $M_k$ is at most
$j M^{1/j}=o(\lambda^\nu M^{1-\nu}/\ell^{4+\nu})$ by the choice
$\log M=j!$. Dividing by \eqref{fix:modulus} gives a lower bound
of order $\ell^{2+\nu}$ for all sufficiently large $j$.
At $p=1$ the factor $M^{1-\nu}$ disappears and this last comparison
no longer holds.
\end{proof}
\end{document}